%% file: manuscript.tex
\documentclass[12pt]{article}

\usepackage[T1]{fontenc}

\usepackage{mathpazo}
\usepackage{microtype}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage[labelfont=bf,font=small,margin=1em]{caption}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xcolor}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\vtag}[1]{{\unskip\nobreak\hfil\penalty50\hskip1em\null\nobreak\hfil
  \mbox{\textup{\textsf{\footnotesize[#1]}}}\parfillskip=0pt
  \finalhyphendemerits=0\par}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}

\DeclareMathOperator{\Tr}{Tr}

\makeatletter
\renewcommand{\maketitle}{\begin{center}
  {\LARGE \@title\par}\vspace{.6em}{\large \@author\par}
  \vspace{.4em}{\small \@date\par}\end{center}\vspace{.25em}}
\makeatother
\newcommand{\papersubtitle}{How close can one state come to uniform odds in three measurements in dimension six?}
\hypersetup{pdftitle={One equator, three axes: \papersubtitle},pdfauthor={Noah Erlwein}}
\title{One equator, three axes\\[0.3em]
\large \papersubtitle}

\author{Noah Erlwein\\[-1pt]\small Invariant Systems\quad\href{mailto:noah@invariantsystems.io}{noah@invariantsystems.io}\\
\small\href{https://orcid.org/0009-0008-7142-5475}{ORCID 0009-0008-7142-5475}}
\date{Version 1.6 \quad Preprint \quad 4 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Prepare two independent copies of a pure state of a six-level
quantum system. Measure both in the same setting,
chosen uniformly from three mutually unbiased bases. How rarely can
the answers match? Two fair dice match one time in six, about
\(16.67\%\). Pure states cannot do as well. In complex dimension six
the minimum ranges
from \(17.07911\%\) to \(17.75586\%\) in the continuous family
and is \(17.95876\%\) for the isolated triple (rounded).
The classification of triples
by C\'ardenes Wuttig and Tindall and by Jaswal gives the scope
of the complex result. The new result is a map of the family.
It classifies the minimizing pure states up to phase for every triple
in the family, by a computer-assisted proof. Along each interior
direction in a
\(30^\circ\) sector, one group of six gives way to another exactly
once. Twelve states tie at the crossing. At the real-axis crossing
a third group joins them, making eighteen. Over the quaternions the
isolated triple
extends to four bases. Among 384 isolated rays and eight circles
unbiased to all four, the largest orthogonal set has size two.
Whether three orthogonal rays can all be unbiased to this quartet remains open.
\end{abstract}

\input{opening}
\input{context}
\input{family}

\input{atlas}
\input{family-proofs}

\section{The isolated triple and its agreement score}\label{j:settings}

Sections~\ref{j:settings} to~\ref{j:certificate} concern the one
triple that lies off the map. Its three settings are the buttons of
the compass picture in Section~\ref{sec:why}. This section writes
them down, defines a score that measures fairness, and states the
sharp bound (Theorem~\ref{j:wall}). Corollary~\ref{j:agreement} says
the same thing in terms of the match rate.

Write \(\CC^6=\CC^2\otimes\CC^3\). On the qubit use the Pauli
eigenbases \(Z_2,X_2,Y_2\). On the qutrit use the standard basis
\(Z_3\) and the three bases
\[
  Q_t[r,c]=\omega^{tr^2+rc}/\sqrt3,\qquad
  \omega=e^{2\pi i/3},\qquad r,c,t\in\ZZ/3 .
\]
The three settings are
\[
  \mathcal T=\{Z_2\otimes Z_3,\quad X_2\otimes Q_0,\quad
                         Y_2\otimes Q_1\}.
\]
The unused qutrit basis \(Q_2\) is unbiased to all three qutrit
readings. These conventions give the triple \(T_0\) of McNulty and
Weigert \cite{McNultyWeigert2012all}. Up to order and phases of
columns, \((X_2\otimes Q_0)^\dagger\) exchanges the first two bases
and sends the third to \(Y_2\otimes Q_2\). This identifies \(\mathcal
T\) with the isolated triple of \cite[Eq.~(30)]{CardenesTindall2026}.

For a unit vector \(v\), let \(p^{(i)}_j=|\langle w^{(i)}_j,v\rangle|^2\)
be the probability of outcome \(j\) in setting \(i\). Define the score
\begin{equation}\label{j:score}
 f(v)=1-\frac65\sum_{i=1}^3\sum_{j=1}^6(p^{(i)}_j-1/6)^2 .
\end{equation}
Perfect fairness gives \(f=1\). The factor \(6/5\) comes from the
squared Hilbert--Schmidt norm \(5/6\) of \(vv^*-I_6/6\). In this
normalization \(f\) is the fraction of that squared norm left after
orthogonal projection away from the three spaces of diagonal
traceless observables. Within a basis its six centered projectors
have Gram matrix \(I-J/6\), the identity on zero-sum coefficients.
Across two unbiased bases their inner products vanish. The three
squared projections therefore add to the sum in \eqref{j:score}, and
\(0\le f\le1\).

\begin{theorem}[sharp bound for the isolated triple]\label{j:wall}
For pure states in \(\CC^6\),
\[
 \max_{\|v\|=1} f(v)=W=\frac{88+3\sqrt6}{100}\simeq0.95348.
\]
An entangled state attains the maximum and gives the same six
probabilities, up to order, in all three settings.
\end{theorem}

Section~\ref{j:witness} gives the state. Section~\ref{j:certificate}
proves the upper bound. The operational form of the theorem follows
from the definition of \(f\).

The score and the match rate of Section~\ref{sec:intuition} are the
same quantity on two scales. If \(\bar C\) is the match rate, then
\(f=(8-18\bar C)/5\), as the proof below shows. A high score
therefore means a low match rate, and the largest score corresponds
to the floor. In the notation of Section~\ref{family:range},
\(\bar C=F_{\mathcal T}(v)\).

\begin{corollary}[two-copy agreement]\label{j:agreement}
Prepare two independent copies of the same pure state. Choose a
setting uniformly from \(\mathcal T\) and measure both copies in that
setting. Their probability of agreement \(\bar C\) satisfies
\[
  \frac{24-\sqrt6}{120}\ \le\ \bar C\ \le\ \frac49 .
\]
Both endpoints are attained.
\end{corollary}
\begin{proof}
In setting \(i\) the agreement probability is \(C_i=\sum_j(p^{(i)}_j)^2\).
Thus \(\bar C=(C_1+C_2+C_3)/3\) and
\(f=(8-18\bar C)/5\). The certificate bounds \(f\) above by \(W\),
and the state in \eqref{j:vector} attains the resulting lower endpoint.
For the upper endpoint, Theorem~1, Eq.~(4) of Wu, Yu and M{\o}lmer
\cite{WuYuMolmer2009} gives \(3\bar C\le 1+(3-1)/6=4/3\).
A basis vector has \(C_i=1\) in its own setting and \(1/6\) in the
other two, attaining \(4/9\).
\end{proof}
The lower endpoint gives a sharp upper bound, or certainty relation,
for the mean linear entropy \(1-\bar C\) \cite{Sanchez1993,Puchala2015}.
For \(L\) equally likely settings, Pucha{\l}a et al.\ assign each
setting--outcome pair probability \(p_j^{(i)}/L\), so their purity is
\(\mathcal P=\bar C/L\) \cite[Eqs.~(18)--(19)]{Puchala2015}.
Their spectral bound uses a positive semidefinite matrix on the
\(6^2-1=35\) traceless coordinates. The six centered projectors in
each basis sum to zero, so the three bases span at most \(3(6-1)=15\)
directions. The matrix therefore has least eigenvalue zero, giving
\(\bar C\ge 1/6\) \cite[Theorem~1, Eqs.~(20)--(22)]{Puchala2015}.
Canturk and Gedik proposed a Shannon-entropy test for extending
a triple in dimension six \cite{CanturkGedik2021}.

The choice of triple matters. For the second product triple \(T_1\),
keep the first two settings and pair the two \(Y_2\) outcomes with
\(Q_1,Q_2\), respectively \cite[Eq.~(40)]{McNultyWeigert2012all}. A
state in the June preprint attains \(f=(1163+38\sqrt3)/1265\)
\cite[Secs.~9.3--9.4]{ErlweinJune2026}.
Theorem~\ref{thm:center} proves this score is optimal for \(T_1\)
and identifies all 36 attaining rays. Its agreement floor \(0.17461\)
is below the isolated minimum \(0.17959\).
Purity matters too. For \(e\) a
column of \(Q_2\), the rank-two state \(I_2/2\otimes ee^*\) gives probability
\((1/2)(1/3)=1/6\) for every outcome of the isolated triple.

\section{Why two restrictions give the same score}\label{j:geometry}

This section derives the compass picture of
Section~\ref{sec:why}. It looks at two restricted kinds of state.
Product states score at most \(4/5\). States whose qutrit part reads
fairly in the three settings score exactly \(4/5\). Both fall short
of \(W\). So a state that attains \(W\) must be entangled, and its
qutrit odds must be unequal in some setting.

For a pure product state, write \(A_i=\sum q_j^2\) and \(B_i=\sum r_l^2\)
for the qubit and qutrit collision probabilities in setting \(i\).
Then \(C_i=A_iB_i\). If \(n_i\) are the \(X,Y,Z\) axes and \(u\) is
the needle, the unit Bloch vector of the qubit,
\(A_i=(1+(n_i\cdot u)^2)/2\). The three axes give \(\sum_i(n_i\cdot u)^2=1\), so \(\sum_i A_i=2\). Since
\(B_i\ge1/3\), we have
\(\bar C\ge2/9\), or \(f\le4/5\). Equality is attained by any
pure qubit paired with a vector from \(Q_2\).

\begin{proposition}[uniform qutrit readings]\label{prop:qutrit-agreement}
Let \(v\) be a pure state in \(\CC^2\otimes\CC^3\). If its qutrit
marginal gives each outcome probability \(1/3\) in each of
\(Z_3,Q_0,Q_1\), then its mean two-copy agreement over \(\mathcal T\)
is \(\bar C=2/9\), for every Schmidt weight.
\end{proposition}
\begin{proof}
The qubit needle now describes the state conditioned on the qutrit
outcome. The four qutrit
bases give four perpendicular two-dimensional spaces of traceless
diagonal observables. They fill the eight-dimensional space. The
reduced qutrit state is therefore diagonal in \(Q_2\), with rank at
most two. For two vectors \(e_0,e_1\) of \(Q_2\) and orthonormal
qubit states \(\chi_0,\chi_1\), Schmidt decomposition gives
\[
  v=\sqrt{\lambda}\,\chi_0\otimes e_0+
    \sqrt{1-\lambda}\,\chi_1\otimes e_1 .
\]
For a fixed qutrit reading \(b_j\), the ratio
\(\langle b_j,e_1\rangle/\langle b_j,e_0\rangle\) has modulus one.
The three ratios sum to zero by orthogonality of \(e_0,e_1\), so
their phases are one third of a turn apart. The three conditional
qubit directions form a triangle at height \(h=2\lambda-1\) around
the pole \(k\) of \(\chi_0\). All three settings share this pole.

Figure~\ref{j:compass} shows these directions at the equator.

Perfect fairness of the joint outcomes would also make the qubit
marginal uniform along \(X,Y,Z\), forcing \(h=0\).
McNulty and Weigert used the reduced states and the three equally
spaced phases to prove the obstruction
\cite[Eqs.~(8)--(28)]{McNultyWeigert2012impossibility}.
Sun gave the four-space decomposition and the conditional-qubit
form drawn in Figure~\ref{j:compass} \cite[Lemma~8.1]{Sun2026}.

The same geometry yields an exact identity at every latitude. Let
\(u_{ij}\) be the conditional Bloch direction and \(n_i\) the
measurement axis. Each of the three triangles has the same second
moment
\[
 M=\sum_j u_{ij}u_{ij}^{\mathsf T}
 =3h^2kk^{\mathsf T}+\tfrac32(1-h^2)(I-kk^{\mathsf T}).
\]
Consequently \(\sum_{ij}(n_i\cdot u_{ij})^2=\Tr M=3\).
The two joint probabilities at qutrit outcome \(j\) are
\((1\pm n_i\cdot u_{ij})/6\). Their squared deviations from
\(1/6\) sum to \((n_i\cdot u_{ij})^2/18\).
Equation~\eqref{j:score} now gives \(f=4/5\), hence
\(\bar C=2/9\).
\end{proof}
A pure state with mean agreement below \(2/9\) must therefore be entangled and must have unequal
qutrit probabilities in at least one setting.

\section{The state that attains the bound}\label{j:witness}

Here is one such state in the computational basis, ordered by qubit
index first. Write \(\xi=e^{i\pi/6}\) and \(\eta=e^{i\pi/3}\). The
matrix with columns \(w_0,w_1,w_2\) is
\[
 \begin{pmatrix}
 1-\eta-i & \eta-i     & \xi+\eta\\
 1-\eta-i & 1-\xi-\eta+i & -1-\xi+i\\
 \xi+\eta   & 1-\xi-\eta+i & \xi+\eta\\
 -\eta    & -1+\eta    & 1\\
 -\eta    & 1       & -1+\eta\\
 1     & 1       & 1
 \end{pmatrix}.
\]
They are mutually orthogonal. Their squared norms are
\(N_0=N_2=3(3+\sqrt3)\) and \(N_1=3(3-\sqrt3)\).
Put \(\hat w_j=w_j/\sqrt{N_j}\) and set
\[
 \begin{aligned}
 n_a&=(13+2\sqrt{30}-3\sqrt5-2\sqrt6)/40,\\
 n_b&=(13-2\sqrt{30}+3\sqrt5-2\sqrt6)/40,\\
 n_c&=(7+2\sqrt6)/20 .
 \end{aligned}
\]
These positive weights sum to one. The attaining state is
\begin{equation}\label{j:vector}
 v_*=\sqrt{n_b}\,e^{-i\pi/3}\hat w_0+
     \sqrt{n_c}\,e^{i\pi/3}\hat w_1+\sqrt{n_a}\,\hat w_2 .
\end{equation}
In every setting its six outcomes have probabilities
\(\{a,a,b,b,c,c\}\), where
\[
 a,b=\frac{21+\sqrt6\ \pm(6\sqrt2-3\sqrt3)}{120},
 \qquad c=\frac{9-\sqrt6}{60}.
\]
These are approximately \(22.28\%\), \(16.80\%\), and \(10.92\%\),
against \(16.67\%\) for each fair outcome.
Appendix~\ref{app:witness} checks the probability of each labeled outcome. Substitution into \eqref{j:score} gives
\[
 f(v_*)=1-\tfrac{36}{5}\big[(a-\tfrac16)^2+
                        (b-\tfrac16)^2+(c-\tfrac16)^2\big]=W.
\]
The qubit probabilities of this state are approximately \(55.48\%\)
and \(44.52\%\) in every setting, up to order. The qutrit gives two
outcomes probability \((21+\sqrt6)/60\) and the third
\((9-\sqrt6)/30\). The Schmidt weights of the exhibited state are
\((7+2\sqrt6)/20\) and \((13-2\sqrt6)/20\).

\section{Why no pure state can do better}\label{j:certificate}

The upper bound has a short logical shape. A function \(G\) of the
state measures the gap between \(W\) and the score. A certificate
expresses \(G\), times a positive factor, as a quadratic form with a
positive semidefinite matrix \(Q\). Such a form is never negative,
so neither is \(G\). A program checks the identity and the positivity
of \(Q\) in exact arithmetic.

For any \(v\in\CC^6\) write \(\delta_j(v)=|\langle w_j,v\rangle|^2-
\|v\|^2/6\), with \(w_j\) now running over the eighteen columns of
\(\mathcal T\). It suffices to prove
\[
 G(v)=\sum_{j=1}^{18} \delta_j(v)^2-\frac{4-\sqrt6}{40}\|v\|^4
 \ \ge\ 0 .
\]
Indeed, on unit vectors \(G=\tfrac56(W-f)\).
Let \(\sigma(v)\in\CC^{21}\) be the symmetric degree-two coordinates of
\(v\otimes v\), and let \(\tilde z(v)\in\RR^{441}\) give the real
coordinates of the Hermitian matrix \(\sigma(v)\sigma(v)^*\).
The exact certificate supplies a real symmetric matrix \(Q\) over
\(\QQ(\sqrt2,\sqrt3)\) such that
\begin{equation}\label{j:certificate-id}
 \tilde z(v)^{\mathsf T}Q\tilde z(v)=G(v)\|v\|^4,\qquad Q\succeq0 .
\end{equation}

The independent Python program \nolinkurl{verify_global_certificate.py}
reads the stored \(Q\) and its positivity witness. It verifies both
assertions in \eqref{j:certificate-id} using only the standard library.
One run on an AMD Ryzen~7~7730U laptop took 297 seconds
(Python 3.12.14). The open reader includes this check~\cite{ErlweinReader}.
For the identity, expand both sides in the \(126\) degree-four
monomials in \(v\) and their conjugates. The two coefficient matrices
agree exactly. For positivity, \(Q\) kills \(71\) specified columns.
In a complementary basis its remaining \(370\)-dimensional block
has positive diagonal and is strictly diagonally dominant. The
change of basis is invertible, so \(Q\) is positive semidefinite.
Appendix~\ref{app:certificate} specifies the coordinates, archive files,
replay command and exact checks.
Thus \(G(v)\ge0\) for every nonzero \(v\). Together with
\eqref{j:vector}, this proves Theorem~\ref{j:wall}.

\input{isolated-orbit}

The pieces now combine. The next corollary gives the floors of all
complex triples.

\AllComplexAgreementCorollary

\section{Four quaternionic bases and an unextendible pair}\label{j:quartet}

The last two technical sections leave the complex numbers. Over the
quaternions the isolated triple gains a fourth setting
(Proposition~\ref{prop:h6}), and some states are unbiased to all four.
The question becomes how many such states can be mutually orthogonal.
This section constructs the four bases and one orthogonal pair of
such states (Proposition~\ref{prop:pair}). It then shows that no
state unbiased to all four is orthogonal to both members of the pair
(Proposition~\ref{prop:no-third}).
Section~\ref{sec:quat-extensions} treats a much larger list.

Use right quaternionic columns with
\(\langle x,y\rangle=\sum_r\overline{x_r}y_r\). Choose \(i,j\) with
\(i^2=j^2=-1\), \(ij=-ji\), and use \(\RR+\RR i\) as the complex plane.
A two-level quaternionic system has five perpendicular measurement axes
\cite[Theorem~5.3]{ChterentalDjokovic}. A needle along either of the
two extra axes is perpendicular to all three Pauli axes. I pair one
extra axis with the unused qutrit basis. Order-six quaternionic
Hadamard matrices give pairs of unbiased bases, and doubling
constructions for individual matrices are known
\cite{FarkasKaniewskiNayak2023,BarreraDietrichLionis2024}. Here the
four bases must be unbiased for all six pairs simultaneously.

\begin{proposition}[the quartet]\label{prop:h6}
There are four mutually unbiased bases of \(\mathbb H^6\) whose
first three are the isolated complex triple.
\end{proposition}
\begin{proof}
Take \(B_0\) to be the coordinate basis. Index the coordinates by
\((r,k)\), with \(r=0,1,2\) and \(k=0,1\). For \(t=0,1,2\) the six
columns of \(B_{t+1}\) have entries \(x_r g_k\), where
\[
  x_r=\omega^{tr^2+rc}/\sqrt3,\qquad
  g=(1,\epsilon a_t)/\sqrt2,\qquad
  (a_0,a_1,a_2)=(1,i,j),\quad c\in\ZZ/3,\quad\epsilon=\pm1 .
\]
Take a second column \(y_rg'_k\), with sign \(\epsilon'\) and axis
\(a_{t'}\), and put \(z=\sum_r\bar x_r y_r\in\CC\).
Their inner product is \(\sum_k\bar g_k z g'_k\). Within one setting,
distinct qutrit columns give \(z=0\). Equal columns give \(z=1\) and
the inner product is \((1+\epsilon\epsilon')/2\).
Across settings the qutrit bases are mutually unbiased, so
\(|z|^2=1/3\). At least one of \(g,g'\) has complex entries and
commutes entrywise with \(z\). Since
\(\operatorname{Re}(\bar a_t a_{t'})=0\),
\(|\langle g,g'\rangle|^2=|1+\epsilon\epsilon'\bar a_t a_{t'}|^2/4=1/2\).
The quaternion norm is multiplicative, so the squared overlap is
\(1/6\). Every entry also has squared norm \(1/6\), giving the comparison
with \(B_0\). Reordering to \((k,r)\) identifies the first three
bases with \(\mathcal T\).
\end{proof}
For any four mutually unbiased bases of \(\CC^d\), take coordinates
in the first basis and use the other three as the \(x\)-columns above,
always multiplying in the order \(x_rg_k\). The qutrit factor \(1/3\)
becomes \(1/d\), giving four bases in \(\mathbb H^{2d}\) with squared
overlap \(1/(2d)\).

\begingroup
\renewcommand{\vtag}[1]{}
\begin{proposition}[two further unbiased vectors]\label{prop:pair}
There are two orthogonal unit vectors of \(\mathbb H^6\), each
unbiased to all four bases of Proposition~\ref{prop:h6}.
\vtag{machine-verified; exact arithmetic}
\end{proposition}
\begin{proof}
Write a candidate as \(v=(1,y)/\sqrt6\) with \(y\in\mathbb H^5\), which
fixes the right scalar. Unbiasedness to \(B_0\) says that the five
coordinates of \(y\) have norm one. Unbiasedness to each \(B_{t+1}\)
is five equations, the sixth following from Parseval. Together these
are twenty real quadratic equations \(F(y)=0\) in twenty real unknowns,
with coefficients in \(\QQ(\sqrt3)\). The program
\nolinkurl{proofs/verify_mub6_unbiased_pair.py} takes a rational point
\(y_0\) and a rational matrix \(A\) close to the Jacobian of \(F\) at
\(y_0\). It verifies with rational bounds that the map
\(y\mapsto y-A^{-1}F(y)\) sends the box of radius \(10^{-9}\) about
\(y_0\) into itself and contracts it. Its fixed point is a zero of
\(F\), which gives a unit vector \(v\) unbiased to all four bases.

Let \(v'\) be \(v\) with the sign of its three \(k=1\) coordinates
reversed. This leaves the norms of the coordinates unchanged and
exchanges the columns \(\epsilon=\pm1\) of every \(B_{t+1}\), so \(v'\)
is unbiased as well. Finally
\(\langle v,v'\rangle=\sum_r\bigl(|v_{r0}|^2-|v_{r1}|^2\bigr)=0\),
because all six coordinates of \(v\) have squared norm \(1/6\).
\end{proof}
\endgroup

Appendix~\ref{app:pair} gives the contraction bounds and explains how the
second checker verifies the same center using a different matrix.

\begin{proposition}[nonextension of the exhibited pair]\label{prop:no-third}
Let \(v\) be the vector certified in Proposition~\ref{prop:pair} and
let \(Dv\) be its partner, where \((Dv)_{rk}=(-1)^k v_{rk}\).
No unit vector in \(\mathbb H^6\) unbiased to \(B_0,B_1,B_2,B_3\) is
orthogonal to both \(v\) and \(Dv\). In particular, no fifth basis
unbiased to these four can contain both rays.
\end{proposition}
\begin{proof}
Orthogonality to the pair, together with equal coordinate norms, fixes
the form of the relative phases in each coordinate parity. Adding the
unbiasedness equations for the two signs leaves at most two choices for
the phase axes. Subtracting those equations gives a real linear system
for a unit quaternion. In both cases the system has full column rank.
Appendix~\ref{app:no-third} gives the reduction and exact rank bounds.
\end{proof}

\input{quaternion-extension}
\input{interpretation}

\section*{Methods and availability of the checks}

\paragraph{How the checks work.}
AI-assisted numerical searches proposed states, neighborhoods and
matrices. Floating-point computations sometimes generate rational
trial matrices. The program tests the resulting inequalities in
exact or outward-bounded arithmetic. This use of approximations and
certified residuals follows the distinction surveyed by Rump
\cite[Secs.~10, 13]{RumpVerification2010}.
The proofs use exact field arithmetic, modular rank certificates or
outward-rounded intervals as specified in the corresponding sections.

\paragraph{Checking the earlier results.}
The open version~1.5.1 reader package \cite{ErlweinReader} brings together
the inputs for the isolated triple, the quartet and its specified pair,
the family extrema, the center and the larger quaternionic exclusions.
Table~\ref{tab:evidence} identifies each earlier check.
Extract the self-contained reader ZIP. With Python~3.11 or later,
NumPy and assertions enabled, run this command from its root:
\begin{quote}\small\ttfamily\raggedright
python -B verify.py full -{}-receipt full.json
\end{quote}
This runs all ten earlier jobs offline and writes their outcomes to
\texttt{full.json}. To check just the center, use
\texttt{python -B verify.py center}. The classifications cited in
Section~\ref{sec:context} are external inputs. The earlier Lean builds
are documented separately. Previously released materials retain their
published licenses.

\paragraph{The new map.}
Section~\ref{sec:mapproof} gives the mathematical argument for
Theorem~\ref{thm:map} and states the inequalities needed for each
region. The author's programs checked these inequalities on 478 inner
patches and 978 outer pieces. The full-map programs and computational
certificates are held privately. Readers can follow the reductions
here. Replaying the full-map computations requires the private files.
This preprint has yet to be peer reviewed.

\paragraph{Formal proof.}
Lean~4 proofs cover two small regions of the map. Each is complete
inside Lean and uses only its three standard axioms. The first
region is a narrow strip of
128 adjoining cells, \(17/40\le r\le1/2\) with
\(|\theta-\arctan(5/12)|\le1/26000\) radians. The second is the
closed patch \(0.670\le r\le0.684\), \(0.204\le u\le0.228\), in the
coordinates of Step~4 of Section~\ref{sec:mapproof}. Its angles run
from about \(4.31^\circ\) to \(6.94^\circ\). On each region exactly
six rays attain the floor. Together the two regions make up about
\(0.15\%\) of the sector. Both lie where group \(\mathrm A\) wins
alone, so neither contains an exchange. The full map is not
formalized. The result
for the full map relies on the written reductions and arithmetic
certificates.

\section*{Acknowledgments}
\paragraph{Funding.} This research received no funding.
\paragraph{Competing interests.} I run Invariant Systems, a
for-profit company, and am an inventor on patent applications concerning
quantum computing and hardware verification.

\paragraph{AI disclosure.}
I used primarily Anthropic Claude (Opus~5.5 and Fable~5.2) and OpenAI
ChatGPT~5.5, as well as Codex and locally hosted open-weight models,
for exploration, code, proof drafting and editorial review. My local
environment included the Qwen, gpt-oss and DeepSeek families. The
records do not identify individual local model runs. For version~1.5,
Codex assisted with conjectures, proof reductions, certificate programs
and manuscript drafting. For version~1.6 I used Codex to investigate the
crossings, develop proof arguments and verification code, run and
check computations, prepare figures, and draft and revise the text.
For the readability rewrite of version~1.6 I used Claude (Fable~5.2)
to restructure the text and to draw Figures~\ref{fig:map}
and~\ref{fig:trip}.
The reported replays used these tools and are separate from
independent review by a mathematician.
I reviewed the derivations, code, outputs, citations and prose of
version~1.4. The results added in version~1.5 rest on the machine
checks listed in Table~\ref{tab:evidence}. The map added in
version~1.6 rests on the written reductions and arithmetic checks
described in Section~\ref{sec:mapproof}. I chose the two-copy
experiment and compass picture to explain the results. I take
responsibility for the manuscript.

\input{checker-guide}

\appendix
\input{appendix-witness}
\input{appendix-certificate}
\input{appendix-pair}
\input{appendix-no-third}

\begingroup
\fontsize{10pt}{12.2pt}\selectfont
\let\journalbibliography\thebibliography
\renewcommand{\thebibliography}[1]{\journalbibliography{#1}\setlength{\itemsep}{0pt}}
\raggedright
\bibliographystyle{unsrt}
\bibliography{refs}
\endgroup
\end{document}

%% file: opening.tex
\section{Two boxes, three buttons and a map}\label{sec:intuition}

\subsection{The experiment}\label{sec:experiment}

Imagine a box with three buttons and a little compass inside. Press
a button and a number from one to six lights up. The buttons stand
for three quantum measurements on a system with six levels. How the
box was prepared decides the odds of each number.

Prepare two independent copies of the same pure state. Pick one of
the three buttons at random, each equally likely, and press it on both
boxes. Count a match when the same number lights up twice.

Two fair six-sided dice match one time in six. In 10,000 independent
pairs, expect about 1,667 matches with fair dice and 1,708 with the
quantum boxes even at their lowest match rate. That is about 41 extra
matches on average. In a single run, chance can hide the difference.

The three measurements have a special relationship. Prepare a state
that gives a particular number for certain on one button. Then each
of the other buttons gives six equal odds. Physicists call such
measurements \emph{mutually unbiased}. Can any pure preparation make
all three buttons give six equal odds? If some numbers are more
likely than others, the two boxes land on those numbers together more
often.

We are looking for the smallest match rate possible when both copies
are in the same pure state. A pure state has no extra randomness from
mixing different quantum states. We call that minimum the
\emph{floor} for the three buttons.

In symbols, suppose setting \(B\) gives answer \(j\) with probability
\(p_{Bj}\). The chance both copies give that answer is \(p_{Bj}^2\).
Adding over the six answers and averaging over the three buttons
gives the match rate. If \(T\) denotes the three settings, their
floor is
\[
 m(T)=\min_{\|\psi\|=1}\frac13\sum_{B\in T}\sum_{j=1}^{6} p_{Bj}(\psi)^2 .
\]

With two independent batches of 10,000 pairs, the boxes at the lowest
floor tie or trail the fair dice about one time in five
(Section~\ref{sec:synthesis}).

\subsection{Why no preparation is perfectly fair}\label{sec:why}

The answer to the question is no. For every choice of three such
buttons, each pure preparation gives unequal odds on at least one of
them. Section~\ref{sec:context} gives the sources. A compass shows
why.

\paragraph{A compass inside the six-outcome box.}
For one important choice of buttons you can read each number as a
pair of labels, one of three colors and a plus or a minus. The part
with two answers is a qubit. Its pure states are directions on a
sphere, called the Bloch sphere. Picture each direction as a compass
needle. Read the needle along the vertical axis. Straight up gives
plus every time, straight down gives minus every time, and anywhere
on the equator gives a fair coin flip. Turn the reading axis sideways
and the equator turns with it.

The three buttons read along three perpendicular axes: left--right,
front--back and up--down. A needle reads fairly on a button only
when it lies on that button's equator, at right angles to its axis.
No single needle can be perpendicular to all three.

\begin{figure}[!ht]
\centering
\includegraphics[width=.76\linewidth]{figures/compass.png}
\caption{Look straight down the pole of the qubit sphere (left), then
tilt the same sphere (right). The dots show three possible needle
directions for three equally likely colors when the qubit also reads
fairly in all three settings. Changing the setting can turn the
triangle within this same equatorial plane. Only its pole gives a
fair reading at every vertex. Three perpendicular axes cannot all be
that pole. Section~\ref{j:geometry} derives the picture.}
\label{j:compass}
\end{figure}

Entanglement gives the box more freedom. Think of the color as
choosing which small compass needle you get to read. Once you see
the color, the needle can point a different way. Suppose that in each
of the three settings the colors are equally likely and the overall
plus and minus probabilities are equal. Then
the three needles sit at the corners of a triangle on a single
equator (Figure~\ref{j:compass}). A button reads all three needles
fairly only if its axis is the pole of that equator. The three
buttons have three different axes, and only one axis can be the pole.
That is the picture in the title: one equator, three axes.

So entanglement helps, but a fair needle alone can hide an unfair
color. In the best preparation for these particular buttons, one
color occurs only about $21.84\%$ of the time in the first setting.
Given that color, plus and minus are exactly fifty--fifty. Each of
those two joint answers therefore occurs only about $10.92\%$ of the
time, well below one in six (Appendix~\ref{app:witness}). The sphere
pictures the two-answer part of this six-outcome measurement.

\subsection{How close can a preparation come?}\label{sec:howclose}

Some unfairness always remains. How much depends on which three
buttons the box has.

Think of a map where each pin chooses three buttons. Hold the pin
still and try different preparations. The lowest match rate you can
reach is the height of the map there. That height is the floor.
Move the pin and you change the measurements themselves.

\begin{figure}[!ht]
\centering
\includegraphics[width=.94\linewidth]{figures/floor-range.png}
\caption{Each point in the filled segment is the minimum match rate of
some complex triple. The diamond marks the floor at the family center
\(\alpha=0\). The separate dot is the floor of the isolated triple, and
the open circle marks the one-in-six reference.}
\label{fig:floor-range}
\end{figure}

Such a map exists. One continuous family of choices fills a
six-cornered region of the plane. One separate choice,
the \emph{isolated triple}, lies off the map. The cited
classifications place every complex triple in the family or in the
isolated class (Corollary~\ref{family:all}).

In the continuous family the floor takes every value from about
\(17.08\%\) to \(17.76\%\) (Figure~\ref{fig:floor-range}). At the
center of the family, even the best preparation gives about
\(17.46\%\) matches. Exactly 36 preparations tie there. At the low
and high ends, 12 and 24 tie. The isolated triple has a higher floor,
about \(17.96\%\), with 72 best preparations. In these counts, states
differing only by an overall phase count once. So \(17.85\%\), for
example, can be the match rate of a preparation, but it cannot be the
floor of any triple.

\subsection{One trip across the map}\label{sec:trip}

Those counts describe four special places. Which preparations reach
the floor everywhere else? The new result of this version answers
that for every pin in the family (Theorem~\ref{thm:map}). One trip
shows what the answer looks like.

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{figures/winner-map.png}
\caption{Which preparations reach the floor. Each point of the marked
parameter plane is a choice of three measurements, and the numbers
count its minimizing rays. Inside the dashed curve one group of six
wins, and outside it another. On the dashed curve the two tie.
Within a sector each shade is one group of six. Across a solid line
the winning group changes and the shade does not. The shading shows
who wins, not how high the floor is: the match rate can vary within
either region. Solid lines mark persistent ties. Symbols override
line counts. The dashed curve joins estimates at \(0.1^\circ\) steps
and meets the \(30^\circ\) line only as a limit. The proof covers
the angles between samples. The dotted line is the trip of
Section~\ref{sec:trip}.}
\label{fig:map}
\end{figure}

Figure~\ref{fig:map}(a) shows the map. The family repeats twelve
times around its center, so one \(30^\circ\) sector shows everything
(Figure~\ref{fig:map}(b)). Start with the pin
at the center, where 36 preparations tie. Now move the pin outward
along the \(15^\circ\) line.

\begin{itemize}
\item \emph{Stop 1.} Just past the center, six preparations are best.
Call them group~A. They change as the pin moves, but they stay
best. Six others, group~B, are almost as good.
\item \emph{Stop 2.} At radius \(0.684375019\) (rounded), group~B
catches up. Right at this crossing all twelve are equally good.
\item \emph{Stop 3.} Farther out, only group~B is best, until the
pin reaches the edge of the map.
\end{itemize}

Figure~\ref{fig:trip} shows the same trip from the side. Each group
has its own match rate, and the two curves cross once. The floor is
the lower curve. It stays continuous through the crossing, and only
its slope changes there (Corollary~\ref{cor:crease}).

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{figures/trip.png}
\caption{The trip along the \(15^\circ\) line of
Figure~\ref{fig:map}, seen from the side. Each curve is the match
rate of one group of six preparations as the pin moves outward. The
heavy part of each curve is the floor. At positive radii short of the
edge, only A attains the floor before the crossing, A and B attain it
at the crossing, and only B attains it afterward
(Theorem~\ref{thm:map}). Twelve preparations tie at the crossing and
36 at the center. Fair
dice would sit at \(16.67\%\), below the bottom of the plot. The
curves were computed numerically for illustration.}
\label{fig:trip}
\end{figure}

Two changes are easy to confuse. Move the pin and the best match
rate can change. A new group of preparations can also take over.
The first change is gradual. The second is abrupt: at a crossing,
two different groups reach the same floor, and on either side of it
only one of them does.

The same thing happens in every direction strictly between
\(0^\circ\) and \(30^\circ\). There is exactly one crossing, with
group~A inside and group~B outside. The crossings form the dashed
curve in Figure~\ref{fig:map}. Its radius shrinks steadily as the
direction turns from \(0^\circ\) toward \(30^\circ\). The two edges
of the sector are mirror lines of the map, and each has its own rule.
\begin{itemize}
\item On the \(0^\circ\) line a third group, C, is the mirror image
of~B. The two tie beyond the crossing, and at the crossing A, B and C
all tie. That makes eighteen.
\item On the \(30^\circ\) line the mirror swaps A and B. They tie all
the way along it, so there is no crossing on that line. The radius
\(0.6712923873\) (rounded) is the value the crossings approach as the
direction turns toward \(30^\circ\).
\item On the curved edge twelve preparations tie, and at its tip
twenty-four.
\end{itemize}

\paragraph{How can two groups trade places?}
Picture the match rate as a landscape over all preparations. Near a
crossing, group~A sits at the bottom of six valleys and group~B at
the bottom of six others. Each valley has a sharply defined lowest
point. Moving the pin reshapes the landscape. The valleys do not
merge or flatten. Their depths change, and at the crossing they are
exactly level.

The compass says the same thing more sharply. Throughout the family
the preparations sort into spheres, and every preparation lies on
exactly one of them (Section~\ref{sec:map}). Each sphere is a
compass. On a compass that holds a best preparation, the match rate
has a single best axis, and the two ends of that axis belong to the
same group. So groups A and B sit on different compasses. A crossing
is a tie between compasses. It is never one needle swinging from A
to B.

\subsection{What is proved, and how firmly}\label{sec:status}

The statements above are theorems, proved with the help of a
computer. The division of labor is the same throughout. A written
argument reduces each claim to a finite list of inequalities.
Programs then check those inequalities in exact arithmetic or with
bounds rounded outward. Floating-point searches only propose
candidates. No conclusion rests on them.

For the map, calculus does the local work. Near each tracked
preparation it shows that the match rate curves upward, so no second
winner hides nearby. It also shows that the difference between
groups A and B changes sign exactly once as the pin moves out along
any spoke strictly between \(0^\circ\) and \(30^\circ\). Symmetry
explains why winners come in sixes and why the mirror lines carry
ties. Exact polynomial bounds show that every preparation far from
the tracked ones scores strictly higher. Section~\ref{sec:mapproof}
gives the argument.

Three cautions apply.
\begin{itemize}
\item Readers can rerun the ten earlier checks using the version~1.5.1
reader package (Table~\ref{tab:evidence}). For the new map,
Section~\ref{sec:mapproof} gives the proof strategy and the inequalities
checked. The full-map implementation and certificates are private.

\item A formal proof in Lean~4 covers two small regions of the map.
Neither contains a crossing. The full map is not formalized
(see the Methods section).
\item The statement that the family and the isolated triple are the
only choices rests on the classifications cited in
Section~\ref{sec:context}.
\end{itemize}

\subsection{A fourth button}\label{sec:fourth}

What happens if the numbers used for quantum amplitudes are enlarged
from complex numbers to quaternions? The compass gains two more
perpendicular axes, and the compass settings extend to four
(Proposition~\ref{prop:h6}). Now some preparations do give even odds
in all four settings. Two preparations can be told apart with
certainty by a suitable measurement, yet both give even odds in all
four settings. Could three preparations be told apart with certainty
while all three still give even odds? Sections~\ref{j:quartet}
and~\ref{sec:quat-extensions} give a partial answer. No pair drawn
from 384 isolated preparations of this kind can be completed to
three. Among those 384 and eight circles of further such
preparations, at most two can be told apart with certainty. The
general question remains open.

\subsection{How to read this paper}\label{sec:roadmap}

Four questions organize the proofs. How low can the floor go? How high
can it rise as the settings change? Which preparations attain these
floors? Finally, what happens over the quaternions?

Section~\ref{sec:context} places the questions in the literature.
Section~\ref{family:range} treats the continuous family: the range of
floors (Theorem~\ref{family:spectrum}), the center
(Theorem~\ref{thm:center}), the map (Theorem~\ref{thm:map}) and the
change of slope at a crossing (Corollary~\ref{cor:crease}). The long
certificate proofs for the range and the center come last in that
section and can be skipped on a first reading.
Sections~\ref{j:settings} to~\ref{j:certificate} treat the isolated
triple, including the compass argument. Sections~\ref{j:quartet}
and~\ref{sec:quat-extensions} treat the quaternions.
Section~\ref{sec:synthesis} draws the results together.
Table~\ref{tab:evidence} covers the checks for the earlier results.
Sections~\ref{sec:mapproof} and~\ref{sec:crease} describe the new
checks.

The plain words of this section have fixed meanings in the rest of
the paper.

\begin{center}
\small
\begin{tabular}{@{}p{.25\linewidth}p{.68\linewidth}@{}}
\toprule
In this section & In the mathematics\\
\midrule
box & a quantum system with six levels, \(\CC^6\)\\
preparation & a pure state: a unit vector \(x\), counted up to an
overall phase (a \emph{ray})\\
button, setting & an orthonormal basis; three buttons are a triple
\(T\) of mutually unbiased bases\\
match rate & \(F_T(x)\), the agreement of two copies averaged over
the three settings (written \(\bar C\) in
Sections~\ref{j:settings} to~\ref{j:certificate})\\
floor & \(m(T)\), the minimum of \(F_T\) over pure states\\
best preparations & the minimizing rays; a \emph{group} is six of
them related by symmetry\\
pin, map & the parameter \(\alpha\) of the family \(T(\alpha)\), and
its domain \(D\)\\
crossing & an \emph{exchange}: the pin on a line from the center
where one group gives way to another; its radius is \(R(\theta)\)\\
\bottomrule
\end{tabular}
\end{center}

%% file: context.tex
\section{Which question does the classification leave?}\label{sec:context}

The classification says which triples exist. It does not say how
close one state can come to fair odds for a given triple, or which
states come closest. This section traces what was known and where
the present results fit.

\paragraph{Origins.}
Mutually unbiased measurements arose in the study of complementary
observables and quantum state determination
\cite{Schwinger1960,Ivanovic1981,WoottersFields1989}. McNulty and
Weigert survey the analytic, numerical and computer-assisted work on
composite dimensions \cite{McNultyWeigert2026review}.
Bengtsson et al.\ related triples in dimension six to complex Hadamard
matrices and studied a distance between bases \cite{BengtssonSix}.
Raynal, L\"u and Englert varied four entire bases to maximize their
mean pairwise distance \cite{RaynalLuEnglert2011}. Here the quantity
being minimized is a probability associated with one pure preparation.
I first minimize the match rate for a fixed triple, then vary the triple.
These two choices of variable account for the two optimizations in
Theorem~\ref{family:spectrum}.

\paragraph{Triples in dimension six.}
McNulty and Weigert classified the two product triples up to local
equivalence \cite[Theorem~3]{McNultyWeigert2012all} and proved that
neither admits an additional unbiased vector
\cite[Theorem~1]{McNultyWeigert2012impossibility}. Grassl had earlier
obtained the obstruction for the sixteen triples containing the
standard and Fourier bases \cite[Theorem~2]{Grassl2004}. OpenAI
reported a computer-assisted proof that at most three complex bases
can be mutually unbiased in dimension six \cite{OpenAIMUB2026}.
Matolcsi, Matszangosz, Varga and Weiner had conjectured precisely the
continuous family and the exceptional Fourier triple
\cite[Conjecture~1]{MatolcsiTriplets2026}.

Two subsequent preprints give the classification needed for the
global corollary. C\'ardenes Wuttig and Tindall give the two cases
in Theorem~3(3) \cite{CardenesTindall2026}. Jaswal obtains the same
exhaustion from an order-three symmetry criterion and a finite cover
\cite[Theorems~1.2 and 9.8]{JaswalFamily}. His computer-assisted
statements assume the arithmetic, execution and numerical hypotheses
in his Appendix~A.1. Section~IV.A of C\'ardenes Wuttig and Tindall
deduces strong unextendibility from the classification and the two
obstructions for its cases, Sun's Fourier-localized companion result
\cite[Corollary~9.1]{Sun2026} and the product-triple result of
McNulty and Weigert.

Thus no pure state is unbiased to all three
bases of any triple. This establishes
\(m(T)>1/6\) by compactness. The size of the excess and the states
that attain it are the questions addressed here.

The continuous family comes from Zauner's
construction and Sz\"oll\H{o}si's parametrization
\cite{Zauner1999,SzollosiFamily}. I use Jaswal's domain and symmetries \cite[Sec.~9]{JaswalFamily}.

\paragraph{Bounds on agreement.}
Wu, Yu and M{\o}lmer bound the same sum of squared probabilities
from above \cite[Theorem~1]{WuYuMolmer2009}. A state drawn from one
of the three bases attains their upper agreement bound, $4/9$.
A lower agreement bound asks how evenly the outcomes can be spread
across \emph{all} three settings. In the certainty relation of
Pucha{\l}a et al., the three measurement bases span at most 15 directions
among the 35 traceless Hermitian coordinates. The resulting zero eigenvalue
gives the lower bound \(1/6\). Obtaining a sharp positive excess requires
the rank-one constraint on a pure state
\cite[Theorem~1]{Puchala2015}. Gribling and Polak use symmetry and
noncommutative polynomial optimization to study the existence of sets of
bases \cite{GriblingPolak2024}. Here the variables in the inner
optimization describe a single physical state for specified bases.

\paragraph{Earlier versions of this paper.}
The
isolated triple's lower bound was archived in version~1.3 \cite{ErlweinZenodoV13}, and nonextension of one quaternionic pair in version~1.4 \cite{ErlweinV14}. Version~1.5 \cite{ErlweinV15}
gave the range of floors, all minimizing rays at the two endpoints,
the center and the isolated triple, and the larger quaternionic
exclusion. Theorem~\ref{thm:map} adds the complete map of winners
in the marked continuous family. The published record for the
earlier results is version~1.5. A self-contained reader for its checks
is available in version~1.5.1 \cite{ErlweinReader}.

%% file: family.tex
\section{The continuous family: its floors and its map}\label{family:range}

This section makes the map of Section~\ref{sec:intuition} precise. It
has three main results. Theorem~\ref{family:spectrum} gives the range
of floors over the family. Theorem~\ref{thm:center} gives the floor
at the center and the 36 rays that attain it. Theorem~\ref{thm:map}
says which rays attain the floor at every other point.
Section~\ref{sec:coordinates} sets up the coordinates.
Sections~\ref{sec:map} to~\ref{sec:crease} state, prove and interpret
the map. Sections~\ref{family:minimum} to~\ref{family:center-proof}
prove Theorems~\ref{family:spectrum} and~\ref{thm:center}. Those
proofs are long and do not use the map.

Fix three mutually unbiased bases \(T\) in \(\mathbb C^6\). For \(x\in\mathbb C^6\), write
\[
 F_T(x)=\frac{1}{3}\sum_{B\in T}\sum_{b\in B}|\langle b,x\rangle|^4,
 \qquad m(T)=\min_{\|x\|=1}F_T(x).
\]
For a unit vector \(x\), the first quantity is the agreement of two
independent copies. This is the match rate of
Section~\ref{sec:intuition}. Its homogeneous extension has degree four.
The second is the best that a choice of state can do for the specified
measurements. This is the floor. Changing all three bases by a common
unitary or by complex conjugation preserves \(m(T)\). So do phases,
permutations within a basis, and permutations of the three settings.
Equality states are counted as rays, so a common phase counts once.

\begin{theorem}[Agreement floors of the circulant-block family]\label{family:spectrum}
For the family \(T(\alpha)\) constructed below, the set
\(\{m(T(\alpha)):\alpha\in D\}\) is the closed interval \([E_-,E_+]\).
Its endpoints satisfy
\[
  \begin{aligned}
    0.17079113398914560 &< E_- < 0.17079113398914562,\\
    0.17755863007573567 &< E_+ < 0.17755863007573569 .
  \end{aligned}
\]
In the closed fundamental sector of the continuous family, \(E_-\)
occurs only at \(\alpha=1\) and \(E_+\) only at
\(\alpha_* = e^{i\pi/6}\sqrt{-9+6\sqrt{3}}\). These two triples have
respectively twelve and twenty-four minimizing rays.
\end{theorem}

For example, some member of this family has a floor of exactly
\(17.5\%\). The classification supplies one additional equivalence
class, the \emph{isolated (Fourier) triple}. Corollary~\ref{family:all}
combines its floor with the continuous interval.
Figure~\ref{fig:floor-range} shows both.

\subsection{Coordinates and coverage}\label{sec:coordinates}

A pin on the map is a complex number \(\alpha\) in the domain \(D\)
below. This subsection says how \(\alpha\) determines three bases, why
a \(30^\circ\) sector of \(D\) suffices, and how the computation labels
roots near the edge of \(D\), where they can coincide. A reader who
wants the statements first needs only the domain \(D\), the family
\(T(\alpha)\) and the sector \(0\le\arg\alpha\le\pi/6\).

The circulant-block construction and its root-ordering equivalences
\cite[Lemmas~9.4, 9.6 and 9.7]{JaswalFamily} give a parameter domain
\[
 D=\{\alpha\in\mathbb C:\ |\alpha|^4+18|\alpha|^2+
                          8|\operatorname{Re}(\alpha^3)|\le27\}.
\]
To construct a representative, take the triples of unit roots of
\(f_\beta(z)=z^3-\beta z^2+\bar\beta z-1\), for
\(\beta=\alpha\) and \(-\alpha\). An ordered triple \(r_0,r_1,r_2\)
gives the first circulant row \((1,\bar r_0,r_2)\). If \(A,C\)
are the two resulting circulants, the first two bases are the identity
and the columns of
\(
 6^{-1/2}\left(\begin{smallmatrix}A&C\\C^*&-A^*\end{smallmatrix}\right).
\)
To specify the third basis, let \(\omega=(-1+i\sqrt3)/2\),
\(f_k=(1,\omega^k,\omega^{2k})^{\mathsf T}\), and let \(A_k,C_k\)
be the dot products of the corresponding first rows with \(f_k\)
(without conjugating the rows). Its six columns are
\[
       \frac1{\sqrt6}\begin{pmatrix}f_k\\ \pm\lambda_k f_k\end{pmatrix},\qquad
       \lambda_k=i\,\frac{A_k^* C_k^*}{|A_k C_k|},\quad 0\le k<3 ,
\]
where the stars on the two Fourier coefficients mean scalar complex
conjugation. In particular \(\lambda_k A_k C_k=i|A_k C_k|\), so the
cross term in \(\lvert A_k\pm\bar\lambda_k\bar C_k\rvert^2\) vanishes.
Reordering the roots
gives equivalent triples. Swapping
the blocks, applying the diagonal cube-root phases, and conjugating
reduce the calculation of the floor to \(0\le\arg\alpha\le\pi/6\),
together with \(\alpha=0\).

At the boundary, roots can coincide. The computation covers such points
by marking one root from each cubic. Write these as \(z^{-2},w^{-2}\),
with \(z=e^{is}\), \(w=e^{it}\), and solve \(zX+wY=-(z^{-2}+w^{-2})/2\)
for real \(X,Y\). The other roots of the first cubic are
\(z(X\pm i\sqrt{1-X^2})\), and likewise for \(w,Y\). The coordinates
\(u=\tan(s/2)\), \(v=\tan((t-\pi/2)/2)\) admit a marked representative
of every point in the sector in
\[
 [-65/256,30/256]\ \times\ [-69/256,30/256].
\]
One marks the root of the first cubic closest to \(e^{i\arg\alpha}\)
and the root of the second closest to its negative, allowing ties.
On the displayed rectangle \(\sin(t-s)>0.71\) and
\(\max(|X|,|Y|)<0.98\). This keeps the basis construction smooth
on the rectangles used to bound derivatives. The version~1.5
verification includes the angle bounds for the marking rule.

\paragraph{The second product triple is the center.}\label{family:center}
At \(\alpha=0\) both cubics are \(z^3-1\). Order their roots so that
the first rows of \(A,C\) are \((1,\bar\omega,\bar\omega)\) and
\((1,\omega,\omega)\), respectively. Then \(C=A^*\),
\(C_k=\bar A_k\) and \(\lambda_k=i\). Thus the third basis is
\(Y_2\otimes Q_0\), using the Pauli and qutrit bases of
Section~\ref{j:settings}. The second basis pairs the positive
\(X_2\) outcome with the columns of \(A/\sqrt3\) and the negative
one with those of \(C/\sqrt3\). Their entries are
\(\omega^{-(r-c)^2}/\sqrt3\) and \(\omega^{(r-c)^2}/\sqrt3\),
so the qutrit bases are \(Q_2,Q_1\) up to column phases and order.
Act on the qubit by \(\operatorname{diag}(1,-i)\). It preserves the
standard basis as rays, takes \(Y_2\) to \(X_2\), and takes the
positive and negative \(X_2\) rays to the negative and positive
\(Y_2\) rays. Interchanging the last two settings now gives precisely
the second product triple of McNulty and Weigert
\cite[Eq.~(40)]{McNultyWeigert2012all}. Jaswal also identifies this
product triple as a family member \cite[discussion following
Proposition~9.9]{JaswalFamily}.

\begin{theorem}[The central product triple]\label{thm:center}
At the family center \(\alpha=0\), the indirect product triple \(T_1\)
has agreement floor
\[
                m(T_1)=E_0=\frac{861-38\sqrt3}{4554}
                        \simeq 0.1746117851 .
\]
Exactly 36 pure-state rays attain it, all related by symmetries of the
three measurements.
\end{theorem}

The June preprint exhibits a state attaining \(E_0\) and conjectures
the matching all-state bound \cite[Secs.~9.3--9.4]{ErlweinJune2026}.
Theorem~\ref{thm:center} proves that conjecture and classifies equality.
The center lies strictly between the two boundary extrema in
Theorem~\ref{family:spectrum}. Section~\ref{family:center-proof} gives the proof.

\newcommand{\AllComplexAgreementCorollary}{%
\begin{corollary}[Range over all complex triples]\label{family:all}
Assume the classification of complex triples in dimension six
\cite[Theorem~3(3)]{CardenesTindall2026}, also obtained in
\cite[Theorems~1.2 and 9.8, under the hypotheses of Appendix~A.1]{JaswalFamily}.
The floors of triples of mutually unbiased bases in \(\mathbb C^6\)
form precisely
\[
   [E_-,E_+]\ \cup\ \left\{(24-\sqrt6)/120\right\}.
\]
The isolated triple has the largest floor and has
72 minimizing rays.
\end{corollary}
\begin{proof}
The classification places each triple either in the family of
Theorem~\ref{family:spectrum} or in the class of the isolated triple.
The settings in Section~\ref{j:settings} represent that class. Their
sharp floor is \((24-\sqrt6)/120>E_+\), and
Theorem~\ref{thm:isolated-orbit} counts its equality rays. Agreement is
invariant under all the equivalences in the classification.
\end{proof}}

%% file: atlas.tex
\subsection{Which states reach the floor?}\label{sec:map}

Section~\ref{sec:trip} followed one trip. Pick a direction on the map
and move the pin out from the center. Just past the center at
\(15^\circ\), six preparations are best. At radius
\(0.684375019\) (rounded), six others catch up. Farther out,
only the second six are best, until the pin reaches the edge.
The floor stays continuous through the exchange. This subsection
states the result for every pin. Figure~\ref{fig:map} is its picture.

\paragraph{The words of the statement.}
Write \(\alpha=r e^{i\theta}\) and let \(b=b(\theta)>0\) satisfy
\(b^4+18b^2+8b^3\cos(3\theta)=27\) in the fundamental sector.
A \emph{spoke} is the set of pins with a fixed angle \(\theta\). It
runs from the center \(r=0\) to the \emph{curved edge} \(r=b\). The
spoke \(\theta=0\) is the \emph{real axis}. The spoke \(\theta=\pi/6\)
is the \emph{mirror}, and its outer end is the \emph{tip}.

A group is an orbit of six rays under the symmetries given below.
On an interior spoke, call the group that wins before the crossing
\(\mathrm A\) and the group that wins after it \(\mathrm B\). At
the crossing both attain the floor. The labels follow the winning rays
as the pin moves. Where the proof tracks both branches near the
\(30^\circ\) mirror, reflection
\(\alpha\mapsto e^{i\pi/3}\bar\alpha\) exchanges them. Near the real-axis
crossing the proof also tracks \(\mathrm C\), the reflection partner
of \(\mathrm B\) under \(\alpha\mapsto\bar\alpha\).

\begin{theorem}[Minimizers across the family]\label{thm:map}
There is a smooth, strictly decreasing exchange radius \(R(\theta)\)
on \(0<\theta<\pi/6\), with a continuous extension to both ends.
For \(0<r<b\), the complete list of winning groups is
\[
\begin{array}{c|ccc}
  &r<R&r=R&r>R\\ \hline
0<\theta<\pi/6&\mathrm A&\mathrm A,\mathrm B&\mathrm B\\
\theta=0&\mathrm A&\mathrm A,\mathrm B,\mathrm C&\mathrm B,\mathrm C
\end{array}
\]
On \(\theta=\pi/6\), both \(\mathrm A,\mathrm B\) win throughout \(0<r<b\).
On \(r=b\) there are twelve minimizing rays, except at the tip
\(\theta=\pi/6\), where there are twenty-four. The center has thirty-six.
\end{theorem}

\paragraph{The statement in words.}
Each group has six rays, so the theorem gives these counts.
\begin{itemize}
\item \emph{On a spoke strictly inside the sector.} Group
\(\mathrm A\) wins alone from just past the center up to the exchange radius. At
the exchange radius \(\mathrm A\) and \(\mathrm B\) tie, twelve rays
in all. Beyond it \(\mathrm B\) wins as far as the curved edge.
\item \emph{On the real axis.} The same holds, except that
\(\mathrm C\) ties with \(\mathrm B\). Eighteen rays tie at the
exchange radius and twelve beyond it.
\item \emph{On the mirror.} \(\mathrm A\) and \(\mathrm B\) tie at
every positive radius short of the tip, twelve rays in all. There is
no exchange on the mirror.
\item \emph{At the ends.} Twelve rays tie on the curved edge,
twenty-four at the tip and thirty-six at the center.
\end{itemize}

\paragraph{Where the exchange occurs.}
The real-axis crossing \(R(0)\) and the limit \(\rho=R(\pi/6)\) satisfy
\[
\begin{aligned}
 0.721007785883331137 &\le R(0) \le 0.721007785883331138,\\
 0.671292387275956169 &\le \rho \le 0.671292387275956170 .
\end{aligned}
\]
For every \(\rho<r<R(0)\) there is exactly one crossing angle in
the open sector. No crossing there attains the infimum \(\rho\).
The two groups on the \(30^\circ\) mirror tie even below this radius.
So \(\rho\) is the radius that the crossings approach as the spoke
turns toward the mirror. It is not itself a crossing.
At \(0^\circ\), reflection pairs \(\mathrm B\) and \(\mathrm C\).
At their tie with \(\mathrm A\) the match probability is about
\(17.405606\%\).

\paragraph{Why the count comes in sixes.}
Every triple in the family shares two symmetries. They turn one
minimizing ray into six.
Write \(x=(u,v)\) in two blocks of length three. Let \(P\) reverse
the indices modulo three (\(0\) fixed), \(S\) shift both blocks
cyclically, and \(J(u,v)=(-P\bar v,P\bar u)\).
Both maps permute the rays of each basis. For the block basis this
follows from the circulant form and \(P A P=A^{\mathrm T}\),
likewise for \(C\). For the third basis use \(P\bar f_k=f_k\)
and \(|\lambda_k|=1\). Thus \(S^j x,S^j Jx\) for \(j=0,1,2\)
have the same score. Each \(S^j J\) squares to \(-I\) and is
antilinear, so fixes no ray. A ray fixed by a nonidentity shift
lies at one Fourier frequency. It has at most two outcomes in the
third basis, giving \(F_T\ge (1/2+1/6+1/6)/3=5/18>E_+\).
All six images of a minimizer are therefore distinct.

\paragraph{A compass through every preparation.}
The map \(J\) also gives the compass of Section~\ref{sec:trip}. This
paragraph is an aside. The proof of Theorem~\ref{thm:map} does not
use it.

Let \(y\) be a unit vector. Since \(J\) is antilinear, preserves norms
and squares to \(-I\), the vectors \(y\) and \(Jy\) are orthonormal.
Their span is a qubit inside \(\CC^6\). The map \(J\) carries this
span to itself, so every unit vector in it gives the same span. Each
ray of \(\CC^6\) therefore lies in exactly one such qubit. Write the
unit vectors of the span as \(\mu y+\nu Jy\). Up to phase they are
the points
\[
 \mathbf n=\bigl(2\operatorname{Re}(\bar\mu\nu),\ 2\operatorname{Im}(\bar\mu\nu),\
            |\mu|^2-|\nu|^2\bigr)
\]
of a unit sphere. The map \(J\) permutes the six rays of each basis
and fixes none, so it splits them into three pairs. Take one column
\(\phi_i\) from each pair, nine in all. Put
\(\beta_i=\langle\phi_i,y\rangle\), \(\gamma_i=\langle\phi_i,Jy\rangle\),
\(s_i=|\beta_i|^2+|\gamma_i|^2\) and
\[
 d_i=\bigl(2\operatorname{Re}(\bar\beta_i\gamma_i),\ -2\operatorname{Im}(\bar\beta_i\gamma_i),\
          |\beta_i|^2-|\gamma_i|^2\bigr).
\]
The identities \(\langle J\phi,Jy\rangle=\overline{\langle\phi,y\rangle}\)
and \(\langle J\phi,y\rangle=-\overline{\langle\phi,Jy\rangle}\) give the
two probabilities of pair \(i\) as
\((s_i\pm d_i\cdot\mathbf n)/2\). Also \(|d_i|=s_i\). Squaring and
adding over the nine pairs gives, with
\(M=\sum_i d_i d_i^{\mathsf T}\),
\[
 F_T(\mu y+\nu Jy)=\frac{\Tr M+\mathbf n^{\mathsf T}M\,\mathbf n}{6}.
\]
So each pair of outcomes reads the needle \(\mathbf n\) along its own
axis \(d_i\), as a button reads the qubit needle in
Section~\ref{sec:why}. On this sphere the match rate is a quadratic
form in the needle. Its best directions are the lowest eigenvectors
of the real symmetric \(3\times3\) matrix \(M\). They form two
opposite points, a circle or the whole sphere.

Theorem~\ref{thm:map} gives finitely many minimizing rays at every
parameter. The sphere through a minimizing ray \(y\) therefore holds
exactly one other, \(Jy\), and it belongs to the same group. Since
\(JS=S^{-1}J\), a group of six occupies three spheres. At an
exchange, groups \(\mathrm A\) and \(\mathrm B\) occupy six different
spheres, each with its own best axis. The winner changes because the
lowest values on the spheres of \(\mathrm A\) and of \(\mathrm B\)
pass one another. No needle turns from one group to the other.

\subsection{Proof of Theorem~\ref{thm:map}}\label{sec:mapproof}

The proof is computer-assisted. The following reduction separates
the analytic argument from the inequalities checked by the author's
programs. This subsection gives the argument and says what
the programs must establish.

\paragraph{Plan.}
Closed patches of parameters cover the sector. On each patch the
work has three parts.
\begin{enumerate}
\item \emph{Track.} Locate stationary rays of \(F_T\) near proposed
centers, with their symmetry partners, and bound their tangent
Hessians from below.
\item \emph{Isolate and exclude.} Show that a cap around each tracked
ray contains no second minimizer (Step~1). Show that every ray
outside the caps scores strictly above a tracked one (Step~2).
\item \emph{Compare.} Where more than one group is tracked, compare
their scores (Steps~3 to~5).
\end{enumerate}
The first two parts reduce a comparison with every pure state to a
comparison of finitely many tracked groups. The exchange appears in
the third. The patches fall into three regions: the inner disk
\(r\le0.67\), the band \(0.67\le r\le0.74\) that contains every
exchange, and the outer region up to the curved edge.

\paragraph{Step 1: at most one minimizer in each cap.}
Fix a closed
parameter patch. The first check locates stationary rays near
the proposed centers and gives a positive lower bound \(h\)
on their tangent Hessians. Take \(h\le 1\). All distances below are
projective sine distances \(\sqrt{1-|\langle x,y\rangle|^2}\)
on unit rays. Suppose the motion of each stationary ray from its
fixed center is bounded by \(d\). The checker fits disjoint caps of
radius \(c>d\) with
\((c+d)^2<h/(5/9+h)\).

To see what this buys, fix a stationary ray \(x\) and a unit \(w\perp x\).
Along \((x+zw)/\sqrt{1+z^2}\) with \(z\) real, the excess over \(F_T(x)\)
is \(z^2(a+p z+q z^2)/(1+z^2)^2\). Stationarity removes the linear
term, \(a\ge h/2\), and \(q=F_T(w)-F_T(x)\le 4/9-1/6=5/18\)
\cite[Theorem~1]{WuYuMolmer2009}. At any nonzero stationary point
on this path, eliminating \(p\) by differentiation gives the excess
\[
 \frac{z^2(a-qz^2)}{(3-z^2)(1+z^2)}.
\]
In the same cap, \(z^2<9h/5<3\), so this excess is positive.
Phase alignment puts every other ray of the cap on such a path.
A second minimizer in the cap is impossible.

\paragraph{Step 2: no minimizer outside the caps.}
The second check proves that every ray outside the caps scores
strictly above a feasible value. Away from the center, the
certificates use polynomial inequalities for the score on the
unit sphere. Each is a sum of squares plus terms nonnegative
on the region under test, with positive slack exceeding the
coefficient error. Where an inequality uses a half of state
space, symmetry takes any excluded candidate in the other half
into the tested half. Nonnegative Bernstein weights sum to one,
so the checked bounds hold between parameter values after
subtracting the approximation errors. A minimum exists by
compactness and is stationary. The two checks therefore reduce
a comparison with every pure state to a comparison of the
tracked groups. In particular, no group other than the tracked ones
can win anywhere on a patch, including at an exchange.

\paragraph{Step 3: the inner disk.}
Near the center the proof starts from the six groups of
Theorem~\ref{thm:center}. A distance bound excludes states outside
their neighborhoods. Derivative bounds separate the groups as
\(r\) increases from zero. The inner checks continue the winners
to \(r=0.67\), where only \(\mathrm A\) wins off the mirror.

\paragraph{Step 4: one exchange on each spoke.}
For \(0.67\le r\le0.74\) put \(u=\tan((\pi/6-\theta)/2)\). In this
subsection and the next, \(u\) has this meaning. It is not the marked
coordinate of Section~\ref{sec:coordinates}. The mirror is \(u=0\).
On each spoke the patches tracking both groups form an interval
ending at \(0.74\). Contact checks identify the same stationary
rays on common edges. Put \(G=F_T(\mathrm B)-F_T(\mathrm A)\)
on this interval. Where \(G>0\) group \(\mathrm A\) scores lower, and
where \(G<0\) group \(\mathrm B\) does. At the mirror
reflection
interchanges the two branches. Hence \(G\) is odd in \(u\) and
\(G/u\) extends to \(u=0\). Use this divided difference on patches
touching the mirror. For \(u>0\) it has the sign of \(G\).

Off the mirror, the initial sign is positive
because only \(\mathrm A\) wins at \(0.67\) or on the closed end of
any earlier \(\mathrm A\)-only patch. At \(0.74\) it is negative.
At every possible zero the checked radial derivative is strictly
negative. Thus each zero is a downward crossing, and there can
only be one. This zero is the exchange radius \(R(\theta)\).
At off-mirror zeros the angular checks, including
a separate bound near \(u=0\), give
\(\partial_u G>0\). Implicit differentiation gives
\(dR/du=-\partial_u G/\partial_r G>0\).
Since \(u\) decreases with \(\theta\), the exchange moves inward.

\paragraph{Step 5: the mirror and the third group.}
On the mirror itself \(G\) vanishes throughout the band. This is the
tie of \(\mathrm A\) and \(\mathrm B\) stated in the theorem, and it
is why the mirror carries no exchange.
The divided difference gives the limiting root \(\rho\). It is the
limit of \(R(\theta)\) as the spoke approaches the mirror.

Near the real axis a third group needs a cap of its own. It is
\(\mathrm C\), the reflection of \(\mathrm B\). On the real axis the
two tie by symmetry.
The separate comparison with \(\mathrm C\) is strict off the real
axis wherever that competitor needs a cap.

\paragraph{Step 6: the outer region and the curved edge.}
A second parameter chart uses separations between the unit roots
of the two cubics. It remains regular for the measurement columns
when roots meet. Its square has three sides on the two rays and
the curved edge. The fourth lies at radii between \(0.735\) and
\(0.739\), inside the preceding band. Ordered roots recover the
chart coordinates. The image of the boundary winds once around
every interior point beyond \(0.739\), so the square covers the
remaining sector. The author's computation checks two decompositions of its
closed patches for gaps.

In the open outer region the checks give one orbit at every point.
On overlaps the winning sets must agree because both descriptions
exhaust the minimizers of the same score. Continuity and the
positive Hessian continue this orbit from \(\mathrm B\).
On the curved edge an extra symmetry exchanges two measurements.
A separate inequality excludes a winning orbit fixed by that
symmetry. Comparing the surviving groups gives two on the arc
and four at the tip. The real-axis and mirror comparisons
give the stated ties through the edges. \qed

\subsection{What changes at a tie?}\label{sec:crease}
The curve in Figure~\ref{fig:map} marks a change of preparation.
Does the match rate give that change away? Usually its slope does.
One point on the mirror shows why counting tied states alone
cannot answer the question.

\begin{corollary}[Slope of the floor]\label{cor:crease}
Along each open spoke, the radial derivative of the floor jumps
downward at the exchange. At the limiting point on the mirror
the floor is differentiable but has no quadratic Taylor expansion
in the parameter plane.
\end{corollary}
\begin{proof}
Write \(E_{\mathrm A},E_{\mathrm B}\) for the two local stationary
values. They are analytic near a crossing by the analytic implicit
function theorem, since the Hessians are positive and the roots
defining the measurements are simple. The floor there is the smaller
of the two. With \(G=E_{\mathrm B}-E_{\mathrm A}\) as in Step~4 of
Section~\ref{sec:mapproof}, it equals
\[
  \tfrac12(E_{\mathrm A}+E_{\mathrm B})-\tfrac12 |G|.
\]
Across an open-spoke crossing its radial derivative changes by
\(\partial_r G<0\). Near the limiting point use the signed variable
\(u=\tan((\pi/6-\theta)/2)\), extending across the mirror by reflection.
Oddness gives \(G=u H(r,u^2)\), with \(H\) analytic.
The divided comparison gives \(H(\rho,0)=0\) and
\(\partial_r H(\rho,0)<0\). With \(s=r-\rho\),
\[
 |G|=|\partial_r H(\rho,0)|\,|su|
       +O\big((|s|+|u|)^3\big).
\]
The linear term vanishes. No quadratic form vanishing on both
axes can be positive on both diagonals. Thus the leading term
in \(|G|\) is incompatible with a quadratic Taylor polynomial.
\end{proof}

In Figure~\ref{fig:trip} the first statement is the corner in the
heavy curve at the crossing. The second concerns the single point
where the dashed curve of Figure~\ref{fig:map} runs into the mirror.

\paragraph{How much of the map?}
The fraction inside the dashed curve is
\[
 \frac{\int_0^{\pi/6} R(\theta)^2\,d\theta}
      {\int_0^{\pi/6} b(\theta)^2\,d\theta}.
\]
Since \(R\) decreases and \(b\) increases, upper and lower rectangular
sums suffice. They give \(42.1\%\) inside and \(57.9\%\) outside,
rounded to a tenth of a percent. The ties have zero area. These
fractions measure ordinary area in the marked \(\alpha\)-plane.
They have no interpretation here as probabilities over preparations
or counts of inequivalent triples.

\paragraph{Checks for the map.}
The inner-disk checks start at the 36 center rays and
reach the band that contains the exchanges. The outer-sector checks establish
the stationary values, compare them, and exclude competing rays
through the curved edge. The derivative signs used in
Corollary~\ref{cor:crease} come from the same comparisons.
A further computation shows that the floor has no tangent
plane at the high tip where four groups meet.
A separate numerical check verifies the plotted
radii to \(10^{-5}\) and the rounded areas. It presupposes
Theorem~\ref{thm:map}. The Methods section
gives the size of these checks and their present status.

%% file: family-proofs.tex
\subsection{The weakest triple}\label{family:minimum}

The last three subsections prove Theorems~\ref{family:spectrum}
and~\ref{thm:center}. Each follows one pattern. Exhibit a state.
Prove that no state does better. Count the states that tie. None of
these proofs uses the map.

The lowest floor in the family occurs at \(\alpha=1\). This
subsection first defines its value \(E_-\) exactly. The proof then
has two parts. At \(\alpha=1\) no state scores below \(E_-\), and
exactly twelve rays attain it. Every other triple in the sector has
a strictly higher floor.

At \(\alpha=1\) the root lists are \(\{1,i,-i\}\) and
\(\{1,-1,-1\}\). Use first circulant rows \((1,1,-i)\) and
\((1,1,-1)\) in the preceding formula. The coefficients belong to
\(\mathbb Q(i,\sqrt2,\sqrt3,\sqrt5)\) with positive real square
roots. Indeed \(|A_kC_k|\) is \(\sqrt5\) for \(k=0\) and \(2\sqrt2\)
for \(k=1,2\). Put \(b=(z_0,z_1,1,z_3,z_4,z_5)\) and let \(q\)
list the real and imaginary parts of the five free entries in that
order, alternating real and imaginary. Write \(N(q)=F_{T(1)}(b)\)
using the homogeneous quartic, and \(D_0(q)=1+\|q\|^2\). The ten
real polynomial equations for stationarity are
\[
             D_0\,\partial_jN-4q_jN=0,\qquad 1\le j\le10.
\]
Let \(q_-\) be their unique real zero within \(10^{-6}\) in each
coordinate of the following rational vector (the two rows are consecutive):
\[
10^{-6}\left(\begin{array}{rrrrr}
 511869&848422&-444067&749423&-654776\\
 -343342&997540&-56318&-498659&-836317
\end{array}\right).
\]
Then \(w_-\) is the ray of \(b(q_-)\) and \(E_-=N(q_-)/D_0(q_-)^2\).
This defines the endpoint independently of its decimal enclosure.

\begin{proof}[Proof of the lower endpoint]
There are two minimizations, first over states and then over the
parameter. For the fixed triple, the verifier applies
\(q\mapsto q-Y\nabla(N/D_0^2)(q)\), with \(Y\) the rational inverse of
a midpoint Hessian. For each of two concentric boxes of radii
\(10^{-4}\) and \(10^{-41}\) it bounds the displacement at the center
plus the Lipschitz constant times the radius strictly below the radius.
The Lipschitz constant is below one on both boxes. Banach's theorem
therefore gives a stationary point in the smaller box and uniqueness
throughout the larger. The rational box printed above lies between
these two boxes. Evaluation on the smallest box gives the enclosure
of \(E_-\). At \(\alpha=1\), symmetries of the eighteen measurement rays
give twelve distinct images of \(w_-\). Around each image, in an
orthogonal tangent chart of radius \(a\le0.0415\), the checked local
growth bound is \(F_{T(1)}(x)-E_-\ge a^2/6000\), where \(a\) is
the norm of the tangent displacement. To cover the other states, use
twelve normalized centers \(c_j\) within projective distance
\(10^{-7}\) of those rays and the caps
\(1-|\langle c_j,x\rangle|^2<0.001\). Outside the caps, all the
factors \(0.999-|\langle c_j,x\rangle|^2\) are nonnegative.
Subtract from \(F_{T(1)}\) a sum of these factors with nonnegative
weights \(10^{-6}|q_j(x)|^2\), with \(q_j\) the cubics given in the
certificate. A positive Gram representation, with its coefficient
error bounded, puts the resulting polynomial strictly above an upper
bound for \(E_-\). Every possible equality ray therefore lies inside
a cap, and local growth leaves exactly the twelve rays.

For parameters away from \(\alpha=1\), the certificate first proves
\(m(T(\alpha))>0.1709265\) on \(|\alpha|\le7/8\), using 190
vertex certificates and derivative bounds between vertices.
In the remaining part of the sector, consider a marked square of side
\(h\) and an arbitrary fixed state. If \(M_{uu},M_{vv}\) bound the
absolute coordinate second derivatives of its agreement throughout the
square, the error of bilinear interpolation of its four corner scores
is at most
\[
             h^2(M_{uu}+M_{vv})/8 .
\]
This follows by applying the one-dimensional interpolation remainder
in each coordinate. The bounds used here hold uniformly in the state.
Subtracting this error from the smallest all-state corner bound
therefore gives an all-state lower bound on the whole square. The
certificate subdivides until 2,518 terminal squares have lower bounds
strictly above \(E_-\). The remaining 88 lie inside
\(\max(|u|,|v|)\le7/65536\).

The marked origin represents \(\alpha=1\). On the larger square
\(\max(|u|,|v|)\le1/5000\), the twelve local state estimates are
made jointly in the state and both parameters. The linear terms
vanish at each minimizing ray. The interval Hessian bound, with
the cubic and quartic remainders included, gives a strictly positive
gap for every nonzero joint displacement in these caps. Sixteen
signed Gram certificates give strictness on their complement. The
rational caps left over by the exterior check are contained in the
corresponding local neighborhoods of the twelve exact rays. This covers every state and
every parameter on the remaining squares, including the edges.
\end{proof}

\subsection{The strongest triple in the continuous family}\label{family:maximum}

The highest floor in the family occurs at the tip of the sector.
The outer estimate now has the opposite quantifier. To show that
\(m(T(\alpha))\) is small enough on a square, it suffices to exhibit
one state with small enough agreement there. At the proposed maximizing
parameter, a lower bound must still hold for every state.

To specify \(E_+\) algebraically put \(r=\sqrt{-9+6\sqrt3}\) and
\(\alpha_*=r(\sqrt3+i)/2\), with positive real square roots.
For \(t=\alpha_*,-\alpha_*\) use the ordered root list
\((a,a,\bar a^2)\), where
\[
                 a=\frac{9-|t|^2}{2(3\bar t-t^2)} .
\]
Substitution gives \(f_t(a)=f'_t(a)=0\). Apply the normalized
three-point Fourier transform with entries \(\omega^{-jk}/\sqrt3\)
to both three-coordinate blocks of every basis vector. In these
coordinates take the unit vector \(c\) in the direction of
\[
\begin{pmatrix}
591383678384\\ -172141162279\\ 392046876602\\
-94926110915-164416847070i\\ 627715006598\\ 95997416755-166272403214i
\end{pmatrix}.
\]
With \(e\) the fifth standard unit vector, form the Householder matrix
\(I-(c+e)(c+e)^*/(1+e^*c)\). Let \(U\) consist of its columns other
than the fifth, in order, followed by \(i\) times those five columns.
For \(s\in\mathbb R^{10}\) put \(N(s)=F_{T(\alpha_*)}(c+Us)\) and
\[
              g(s)=(1+\|s\|^2)\nabla N(s)-4sN(s).
\]
These ten real polynomials have algebraic coefficients. The formulas
use \(\mathbb Q(i,\sqrt3,r)\) and the positive real square roots in
the basis and vector normalizations. Define \(s_+\) as the unique
real zero of \(g\) in \(|s_j|\le3\cdot10^{-7}\), \(1\le j\le10\).
Then \(E_+=N(s_+)/(1+\|s_+\|^2)^2\).

\begin{proof}[Proof of the upper endpoint]
A coefficient-checked Gram form gives
\(F_{T(\alpha_*)}(x)\ge L+G(x)\) on the unit sphere,
where \(G\ge0\). The certified constant \(L\) is
\(4438965751882187/(25\cdot10^{15})\).
An explicit trial-state upper bound shows
\(G(x)<4.6\cdot10^{-13}\) at any minimizer. To localize all such
rays, multiply the Gram representation by \(\|x\|^2\) and use the
336 monomials \(x^a\bar x_j\) with \(|a|=3\). Their three cyclic
symmetry classes have dimension 112 each. Three certified positive
matrix factorizations force \(G(x)>4.6\cdot10^{-13}\) outside caps of
projective radius \(1/1500\) around 24 rational centers and their
cyclic translates. Here projective distance between unit rays means
\(\sqrt{1-|\langle x,y\rangle|^2}\).

For each of the 24 centers use the same tangent chart, making its
designated pivot positive. The stationary equations are \(g=0\).
For each cap the verifier supplies a rational matrix \(Y\) and checks
\(\|I-Yg'(0)\|<10^{-6}\), so \(Y\) is invertible. For the map
\(s\mapsto s-Yg(s)\) on the ball of radius \(t\), the following
polynomial majorizes the norm of the image, and its derivative
majorizes the Lipschitz constant:
\[
       B(t)=2\cdot10^{-7}+10^{-6}t+315t^2+
                        260(40t^3+28t^4+8t^5).
\]
At \(t=1/1499\), \(B(t)<t\) and \(B'(t)<1/2\). Banach's theorem
gives existence and uniqueness on each closed ball. Five iterations
of the radius bound place its zero within \(2.01\cdot10^{-7}\) of the
center. The printed box contains the zero and lies inside the
uniqueness ball. Three unitary
symmetries of the exact triple, verified over
\(\mathbb Q(\sqrt3,\sqrt{-9+6\sqrt3},i)\), transport a minimizing
ray into every one of the 24 disjoint uniqueness neighborhoods.
The cyclic translates also land inside these neighborhoods. Compactness
supplies the initial minimizer. Thus each neighborhood contains one
minimizer and these exhaust the equality states.

Over the parameter sector, a cover by 787 terminal squares assigns a
trial state to each square. Corner scores and the same interpolation
estimate give upper bounds for that state throughout its square.
A local comparison with two moving trial states further confines
every possible maximizer to within \(6.70\cdot10^{-7}\) in marked
coordinates of the exact tip.

For the last neighborhood the trial states must agree with a
\emph{true} tip minimizer at their starting point. Choose one of the
minimizers just localized. The two double roots give four equivalent
orderings of the nearby triple by independent swaps. Write \(p_*\)
for the tip in marked coordinates, \(d=(d_1,d_2)=(\Delta u,\Delta v)\),
and \(T_{\epsilon\eta}\) for the ordering that swaps the two colliding
roots of the first cubic if \(\epsilon=-1\), and those of the second
if \(\eta=-1\). Align the unit minimizer \(x\) in phase with its cap
center. For that cap take the two fixed slopes \(y,z\in\mathbb C^6\)
from the v1.5 supplement's \texttt{hessian-audit/slopes.json}, dividing its
integer real and imaginary components by \(10^{10}\). Use the trial vectors
and their mean agreement
\[
\begin{aligned}
 v_{\epsilon\eta}(d)&=x+\epsilon d_1y+\eta d_2z,\\
 H_x(d)&=\frac14\sum_{\epsilon,\eta\in\{-1,1\}}
   \frac{F_{T_{\epsilon\eta}(p_*+d)}(v_{\epsilon\eta}(d))}
        {\|v_{\epsilon\eta}(d)\|^4}.
\end{aligned}
\]
Each normalized trial score bounds the floor of an equivalent triple
from above. Thus \(m(T(\alpha))\le H_x(d)\) and \(H_x(0)=E_+\).
Its first derivative at zero vanishes. Indeed,
differentiating the two cubics at their distinct double roots \(a,b\)
gives \(\overline{d\alpha}=a\,d\alpha=b\,d\alpha\), hence
\(d\alpha=0\). The two roots in each colliding pair have opposite
derivatives. The swaps cancel their linear contributions, and the
signed state slopes cancel in the same average. For starting rays in
all 24 certified caps of radius \(3\cdot10^{-7}\), interval
differentiation verifies \(\nabla^2H_x\preceq-1.22 I\) throughout the
marked square of halfwidth \(7\cdot10^{-7}\). Taylor's theorem yields
\[
                m(T(\alpha))\le E_+-0.61\|d\|^2 .
\]
This strict inequality for \(d\ne0\), together with the outer cover,
proves uniqueness in the sector. For a refined rational coordinate
\(\hat s\) in the uniqueness ball the contraction gives
\(\|\hat s-s_+\|\le2\|Yg(\hat s)\|\). The chart has Lipschitz
constant one and agreement on unit vectors has Lipschitz constant
four. Enlarging the trial-score enclosure by \(8\|Yg(\hat s)\|\)
therefore gives the stated enclosure of \(E_+\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{family:spectrum}]
The domain \(D\) is star-shaped about zero by its defining inequality.
The family gives a continuous map from \(D\) to triples modulo
equivalence \cite[Lemmas~9.6--9.7]{JaswalFamily}.
In a continuous choice of representatives, a change \(T\to T'\)
alters the minimum by at most
\(\sup_{\|x\|=1}|F_T(x)-F_{T'}(x)|\). Compactness of the unit sphere
makes this bound tend to zero. Invariance under changes of
representative gives continuity on the quotient.
The image of \(D\) under \(m\) is therefore the entire closed
interval \([E_-,E_+]\).
\end{proof}

\subsection{The floor at the family center}\label{family:center-proof}

The proof has three parts. An explicit state has match rate \(E_0\),
and symmetries give it 36 distinct images. A sum of squares shows
that no state does better. An algebraic count shows that no further
ray ties.

\begin{proof}[Proof of Theorem~\ref{thm:center}]
Write \(F=F_{T_1}\). I give the state in the product coordinates of
Section~\ref{j:settings}. Let \(S e_r=e_{r+1\bmod3}\) and
\(D e_r=\omega^r e_r\) on the qutrit. Put \(\zeta=e^{i\pi/12}\), and let
\(V\) be the \(\zeta^4\)-eigenspace of the unitary
\[
 U=\frac1{\sqrt2}\begin{pmatrix}-1&1\\1&1\end{pmatrix}
                \otimes (Q_0 S^2).
\]
Here \(Q_0[r,c]=\omega^{rc}/\sqrt3\).
Row reduction gives \(\dim V=2\). Choose \(w_0\in V\) with last two coordinates \(1,0\). Choose
\(w_1\in V\) with last coordinate \(1\) and \(w_0^*w_1=0\).
These conditions determine both vectors uniquely. Set
\[
\begin{aligned}
 l&=(3192-633\sqrt2-326\sqrt3+87\sqrt6)/50600,\\
 d&=(-46+94\sqrt2-92\sqrt3+89\sqrt6)/5060,\qquad
 \delta=(24797-3558\sqrt3)/128018,\\
 z&=l w_0+\bigl(d+\tfrac14\zeta^2(\sqrt\delta-2\sqrt3\,d)\bigr)w_1 .
\end{aligned}
\]
Take the positive real roots. This is the June witness
\cite[Secs.~9.3--9.4]{ErlweinJune2026}. Its exact data also appear in
the v1.3 kit \cite{ErlweinZenodoV13}.
Its unit representative is \(u=z/\sqrt l\). For each of the 18
measurement columns \(b\) put \(p_b=|b^*u|^2\). Direct calculation in
\(\mathbb Q(\zeta,\sqrt\delta)\), using \(zz^*/l\), gives
\[
 \|z\|^2=l,\qquad \sum_b p_b^2=3E_0,\qquad
 \sum_b p_b\,bb^*z=3E_0 z .
\]
The last equation is stationarity in the full projective state space.
The 36 transformations
\((Y^e\otimes S^aD^b)K^k\), with \(0\le a,b<3\) and
\(0\le e,k<2\), send \(u\) to 36 distinct rays. Here \(Y\) is
the Pauli matrix and \(K\) is complex conjugation in the standard
basis. Each generator permutes the rays of each measurement basis.
Equality of rays is checked on their rank-one projectors.

\smallskip\noindent\emph{Lower bound for every state.}
It suffices to show that the degree-six polynomial
\[
      H(x)=\|x\|^2 F(x)-E_0\|x\|^6
\]
is nonnegative. I express it as a sum of Hermitian quadratic forms
in degree-three monomials. Group \(x^p\bar x^q\), where
\((|p|,|q|)=(2,1)\) or \((3,0)\), by their character under the
qutrit clock \(D\). Its three characters give six blocks in all,
of sizes \(42,42,42,20,18,18\). In each block take linear combinations
that vanish on the 36 rays. Clock symmetry reduces evaluation to
12 representatives. The 12 constraints are independent in each block,
leaving spaces of dimensions \(30,30,30,8,6,6\).

Let \(A\) map the six reduced Gram matrices to the coefficients of the
resulting polynomial, allowing arbitrary complex entries for this linear
algebra step. Every product of two vanishing forms has zero value
and zero first derivatives at each witness. The clock-invariant
polynomials of bidegree \((3,3)\) have \(20^2+18^2+18^2=1048\)
coefficients. At the 12 representatives, fix one nonzero projective
coordinate. Vanishing of the value and the ten remaining derivatives
in \(x,\bar x\) gives 132 independent conditions. Exact modular
checks find nonsingular minors at 1009 and 1033. The space satisfying
them therefore has dimension 916. The value and stationarity equations
above put \(H\) in this space.

For completeness, these dimensions allow a small coefficient residual
to be corrected \emph{exactly}. The verifier encloses the witness
coordinates to construct frames for the exact vanishing spaces. For a
rational approximation \(\widehat A\) it proves
\(\|A-\widehat A\|<1/32\) and checks rational matrices \(L,R\) with
\(\|L\|\le2,\ \|R\|\le4,\ \|L\widehat A R-I_{916}\|<1/2\).
Thus the 916th singular value of \(\widehat A\) exceeds \(1/16\),
and that of \(A\) exceeds \(1/32\). Its image is the entire
916-dimensional space. The proposed Hermitian Gram blocks have
coefficient residual less than \(9\cdot10^{-10}\) in Euclidean norm.
An exact correction has combined Frobenius norm less than
\(3\cdot10^{-8}\). Taking its Hermitian part preserves the identity
and this bound. The initial blocks have least eigenvalue greater than
\(1/512\) by exact principal minors. All corrected blocks are therefore
positive definite on their respective vanishing spaces. This proves
\(H(x)\ge0\) and hence \(m(T_1)=E_0\).

\smallskip\noindent\emph{Why there are exactly 36 rays.}
Equality forces every vanishing holomorphic cubic in the last three
blocks to vanish at \(x\). Cubic evaluation at the 36 known rays has
rank 36, leaving \(56-36=20\) such cubics. Their products with the
six coordinate functions span a 90-dimensional space, certified by
nonzero minors at the same two primes. The cubic evaluation pivots
are units at those primes, so the reduced kernel basis lifts to an
exact one. Quartic evaluation is surjective since the first coordinate
is nonzero on all the rays and cubic evaluation is surjective.
Thus the products span \emph{all} \(126-36=90\) quartics vanishing
on the orbit.

Suppose a further ray \(y\) annihilates the cubics and hence those
quartics. Choose representatives with \(h=1\) for one linear form
\(h\) nonzero on the orbit and on \(y\). Choose cubic interpolants
\(L_i\) with \(L_i(u_j)=\delta_{ij}\) on the 36 orbit points.
A linear form separating \(y\) from \(u_i\), multiplied by \(L_i\),
is a quartic vanishing on the orbit when the form is zero at \(u_i\)
and nonzero at \(y\). Then each \(L_i(y)=0\). But
\(h^3-\sum_iL_i\) vanishes on the orbit, forcing
\(\sum_iL_i(y)=1\), a contradiction. Table~\ref{tab:evidence} identifies
the replay for the algebraic data and certificate checks.
\end{proof}

%% file: isolated-orbit.tex
\subsection{All states attaining equality for the isolated triple}\label{sec:isolated-orbit}

The exhibited state is one of 72 ways to attain the isolated triple's
floor.  Each can be obtained by separate operations on the qubit and the
qutrit.  States that differ only by an overall phase count as one ray.

\begin{theorem}\label{thm:isolated-orbit}
Exactly 72 pure-state rays attain
\(\bar C=(24-\sqrt{6})/120\) for the isolated triple.
They form a single orbit under the local unitaries
\[
  |i,j\rangle\longmapsto(-1)^{bi}\omega^{dj}|i+a,sj+c\rangle ,
  \qquad \omega=e^{2\pi\mathrm{i}/3},
\]
where \(a,b,i\) are taken modulo two, \(c,d,j\) modulo three, and
\(s\in\{-1,1\}\).
\end{theorem}

\begin{proof}
Each displayed unitary preserves the three measurements up to outcome
permutations.  On the qubit it acts by a Pauli displacement.  On the
qutrit it permutes the computational basis and takes a Fourier column
with entries \(\omega^{kj^2+mj}/\sqrt{3}\) to the column in the same
basis \(k\) with label \(s(m+d)-2kc\), up to a phase.
The order of probabilities does not affect their sum of squares.
Applying these unitaries to the exhibited state therefore gives only
minimizers.  To count them, the checker applies all 72 operations to its
exact rank-one projector, with entries in
\(\mathbb Q(e^{2\pi\mathrm{i}/24},\sqrt{5})\).
Reduction at the split prime 241 gives 72 distinct matrices, as does a
second reduction at 1201.  Equal projectors in characteristic zero would
have equal reductions.  This proves the lower count.

For an upper count, use the positive semidefinite Gram matrix \(Q\) of
the isolated-triple bound.  At equality the quadratic form vanishes,
so \(Q\widetilde z=0\).  Replace the coordinates of the state and
their conjugates in the Gram coordinate vector \(\widetilde z\) by
independent lists \(x=(x_0,\ldots,x_5)\) and \(y=(y_0,\ldots,y_5)\).
Each of the 441 row equations then has degree two in each list.  Let
\(I\) be their ideal and \(M=\mathbb C[x,y]/I\); write \(M_{d,e}\) for
its part of degree \(d\) in \(x\) and \(e\) in \(y\).
Every physical equality ray yields a zero \(([x],[\bar x])\).

The first rank calculation multiplies the row equations by the six
coordinates \(x_i\).  Their products span at least 1,104 of the 1,176
dimensions in degree \((3,2)\), so \(\dim M_{3,2}\leq72\).
The second sets \(x_0=0\) and multiplies by all quadratic monomials in
the five remaining \(x\) variables.  The products span all 1,470 dimensions
in degree \((4,2)\).  Both ranks are certified by nonzero minors modulo
241 and 1201, where the denominators are invertible.  A nonzero reduced
minor certifies the same minor is nonzero over \(\mathbb C\).
To see why the second calculation controls higher degrees, take a
monomial of bidegree \((d,2)\) after setting \(x_0=0\), for \(d\ge4\).
It factors into a monomial in \(x\) of degree \(d-4\) times a monomial
of bidegree \((4,2)\). The latter vanishes in \(M/x_0M\) by the full
rank just proved. Thus every such monomial vanishes in the quotient.
The cokernel of the multiplication map
\[
   M_{d-1,2}\ \xrightarrow{\ \cdot x_0\ }\ M_{d,2}
\]
is precisely \((M/x_0M)_{d,2}\), so this map is onto for all \(d\ge4\).
Its source in the first step has dimension at most 72. Induction gives
the same bound in every higher degree. No injectivity assumption on
multiplication by \(x_0\) is needed.

Finally, take any \(n\) distinct physical equality rays.  At each ray
one can choose a product of \(n-1\) linear forms in \(x\) that
vanishes at every other ray and is nonzero at the chosen one.  Increase
the \(x\)-degrees to a common \(d\geq\max(3,n-1)\) with a form
nonzero at every ray, and multiply each product by the square of a
linear form nonzero on all their conjugates.  These polynomials give
\(n\) independent evaluations in degree \((d,2)\).  Evaluation
factors through \(M_{d,2}\), so \(n\leq72\).
\end{proof}

All 72 states therefore have the same two Schmidt weights as the
exhibited state and the same six probabilities, up to relabeling, in
each individual setting.  The independent rank implementation also
checks the polynomial expansion by direct substitution before
recomputing the two decisive ranks at 241.

%% file: quaternion-extension.tex
\section{Which pairs can belong to an orthogonal triple?}\label{sec:quat-extensions}

Think of two different messages that a suitable measurement can tell
apart perfectly. Prepare either one and use any of the four
quaternionic settings instead. All six answers come up equally often
for either message. Could three distinguishable messages do the same?
For pure preparations this asks for three mutually orthogonal rays, each
unbiased to the quartet of Proposition~\ref{prop:h6}.
Proposition~\ref{prop:no-third} rules out extending the pair constructed above.
I rule out extending any pair drawn from a much larger set, even when
the proposed third ray is free to lie anywhere in \(\mathbb H^6\).

Let \(\mathcal I\) consist of the roots in the 384 disjoint rational
boxes supplied with the pair-extension certificate. A numerical search
with seed \(493267\), followed by symmetry images, supplied their
centers. In the coordinates
\(v=(1,y)/\sqrt6\) of Proposition~\ref{prop:pair}, the contraction
test proves existence and uniqueness of a zero of the twenty
unbiasedness equations in each box. Right phase has already been
fixed, so these give 384 distinct isolated rays. The catalog
covers these boxes only.

\begin{theorem}\label{thm:quat-isolated-pairs}
An orthogonal triple of rays unbiased to the quartet contains at most
one member of \(\mathcal I\).
\end{theorem}
\begin{proof}
For each of the \(\binom{384}{2}=73\,536\) pairs, enclose the
quaternionic inner product over its two boxes. If any component
excludes zero, the pair cannot be orthogonal. This leaves 816 candidate
pairs. I exclude an arbitrary third ray for every one.

The complex representation sends a unit quaternionic vector \(a+bj\),
with \(a,b\in\mathbb C^6\), to the plane spanned by
\(u=(a,\bar b)\) and \(u'=(-b,\bar a)\). The determinant of the
\(2\times2\) overlap matrix between two such frames is the squared
quaternionic overlap. It follows that each measurement probability
is a linear functional of the bivector \(P=u\wedge u'\).
Its normalization is
\[
             \tau(P)=\sum_{r=1}^{6}P_{r,6+r}
                    =\sum_{r=1}^{6}(|a_r|^2+|b_r|^2)=1.
\]
A third ray orthogonal to a candidate pair would give a plane in their
complex eight-dimensional common complement. In coordinates on this
complement there are 28 bivector coordinates \(p_{ij}\). Unbiasedness
gives five linear constraints per basis. A plane also satisfies the
70 quadratic identities
\[
 p_{ij}p_{kl}-p_{ik}p_{jl}+p_{il}p_{jk}=0
                   \qquad (1\le i<j<k<l\le8).
\]

For 528 pairs I retain twenty independent linear constraints, leaving
eight coordinates \(z\). For another 96 pairs, nineteen leave nine.
After substitution, the quadratics span all 36 or 45 degree-two
monomials, respectively. In particular, each \(z_i^2\) must vanish.
This contradicts \(\tau(P)=1\). The rank checks enclose the exact rays
in their boxes. For a rational proposed left inverse \(L\), an
approximate coefficient matrix \(Q\) and a certified error \(\delta\)
in operator norm, the verifier checks
\(\|I-LQ\|+\|L\|\delta<1\). Thus the true matrix has full column rank.

For the other 192 pairs, seventeen independent constraints leave eleven
coordinates and 66 quadratic monomials. I use the normalization
of a physical ray as well as the quadratic identities.
Lemma~\ref{lem:quat-physical-trace} shows that the two requirements give
contradictory bounds on the same cubic. The checker collects coefficients of
all \(\binom{13}{3}=286\) cubic monomials in eleven variables.
It checks that the indices in this list and the 624 rank exclusions
are disjoint and together account for all 816 candidates.
\end{proof}

The fixed pair of Proposition~\ref{prop:no-third} occurs in this
theorem. In the zero-based ordering of \texttt{expanded-centers.json},
all twenty integers in row 106 equal the center in Appendix~\ref{app:pair}.
Changing signs at the three \(k=1\) coordinates gives row 95
entry for entry. This sign change preserves the equations and the
box radius \(10^{-9}\). Uniqueness in each box identifies the two
rays exactly.

\begin{lemma}[Exclusion by the physical trace]\label{lem:quat-physical-trace}
Write \(m_d(z)\) for the vector containing each monomial of degree \(d\)
once, without weights. Suppose a normalized candidate has trace
\(T'z=1\), coordinates \(\|z\|_2<2\), and satisfies
\(Q'm_2(z)=0\). Let \(T,Q\) be rational approximations with
\(\|T-T'\|_2\le d_T\) and \(\|Q-Q'\|_2\le d_Q\).
For a matrix of multipliers \(L=(L_{hr})\), let \(e\) bound the
Euclidean norm of the coefficient vector of
\[
       (Tz)^3-\sum_{h,r}L_{hr}z_h\bigl(Qm_2(z)\bigr)_r .
\]
If \(2d_T<1/2\) and \(8(e+\|L\|_{\mathrm F}d_Q)<1/8\), the
candidate cannot exist. Matrix \(2\)-norms are induced Euclidean
norms, and \(\|\cdot\|_{\mathrm F}\) is the Frobenius norm.
\end{lemma}
\begin{proof}
The trace gives \(|Tz|\ge 1-d_T\|z\|_2>1/2\).
The multinomial theorem gives \(\|m_d(z)\|_2\le\|z\|_2^d\).
Consequently \(\|Qm_2(z)\|_2\le d_Q\|z\|_2^2\).
Applying Cauchy--Schwarz to the residual polynomial and the multiplier
sum gives
\[
        |Tz|^3\le(e+\|L\|_{\mathrm F}d_Q)\|z\|_2^3<1/8 .
\]
The trace gives the opposite strict inequality.
\end{proof}

Here is how the 192 checks supply the lemma's hypotheses.
Let \(W'\) be a basis matrix for the eight-dimensional complex
complement of the pair and \(V'\) a basis matrix for the kernel of the
seventeen selected measurement constraints in its bivector coordinates.
Then \(P=(\bigwedge^2W')V'z\) and \(\|P\|_2=1\).
Residuals of rational right inverses bound the distances of \(W',V'\)
from proposed matrices \(W,V\) by \(e_W,e_V<0.1\), respectively.
The Gram matrices of the proposals differ from identity by less than
\(0.01\) in operator norm. Each corrected least singular value therefore
exceeds \(\sqrt{0.99}-0.1>0.89\). Taking the exterior square uses two
singular values of \(W'\), so \(\|z\|_2\le0.89^{-3}<2\).

The exact row is \(T'=\tau(\bigwedge^2W')V'\).
If \(w,v\) bound \(\|W\|_2,\|V\|_2\), the trace error is at most
\[
 3\{e_W(2w+e_W)(v+e_V)+w^2e_V\}+100/10^{14}.
\]
The factor 3 bounds \(\|\tau\|_2=\sqrt6\), and the last term covers
rounding to the checker's rational grid. For \(S=10^{14}\) and \(p\)
quadratic monomials the checker uses
\[
 d_Q=\frac{2}{S}
      \left(3\left\lceil S e_V(2v+e_V)\right\rceil+2\max(70,p)\right).
\]
Here the coefficients are those of twice the 70 quadratic identities.
The change in \(V\otimes V\) has norm at most \(e_V(2v+e_V)\).
The map taking the tensor to the identities has norm at most
\(\sqrt6\), since each row uses six signed entries with disjoint
supports across rows. The outer factor 2 accounts for the convention
for off-diagonal monomials. The checker multiplies rational coefficient
matrices to bound \(e\). The archived run gives \(0.00149517928632\)
as the largest upper bound on \(8(e+\|L\|_{\mathrm F}d_Q)\).
The comparison required of every replay is \(8(e+\|L\|_{\mathrm F}d_Q)<1/8\).
Different choices of certified multipliers can give different upper bounds.

There are also eight circles of exact unbiased rays. To specify them,
choose \(m,\ell\in\{0,1\}\), \(s\in\{-1,1\}\), and a complex phase
\(u\). Put \(f=i^m\), set \(w=-\omega^2 f^2\) for \(\ell=0\) and
\(w=-f^2\) for \(\ell=1\), and write \(h=(f,u,w\bar u)\).
With componentwise multiplication denoted by \(\odot\), set
\[
\begin{aligned}
 A&=h\odot(0,si,si)/\sqrt2,\\
 B&=i^{-\ell}h\odot(1,i/\sqrt2,-i/\sqrt2),\\
 C&=i^{\ell}h\odot(1,-i/\sqrt2,i/\sqrt2).
\end{aligned}
\]
The two quaternionic entries in row \(r\) are
\((A_r+B_rj,C_r-A_rj)/\sqrt6\). In each of the four bases every
squared overlap is a Laurent polynomial in \(u\) of orders
\(-2,\ldots,2\). Checking five distinct phases therefore proves
unbiasedness on the whole circle.

The overlap can be checked for every phase. Give the second ray labels
\(m',\ell',t\) and phase \(v\). Set
\((g,r,q)=\bar h\odot h'\), \(D=i^{\ell'-\ell}\),
\(x=\Re(r+q)\), and \(y=\Im(r-q)\). Write the overlap as \(a+bj\).
The displayed coordinates give
\[
  6a=2D\Re(g)+(D+st)x,\qquad
  6b=i(s i^{-\ell'}+t i^{-\ell})y .
\]
If \(m=m'\), then \(g=1\). For distinct \(\ell,\ell'\),
\(36|a|^2=x^2+(2+x)^2\ge2\).
For equal \(\ell,\ell'\) we have \(q=\bar r\). The squared overlap
is \(1/9\) for opposite signs and \((20+16\Re r)/36\ge1/9\) for
equal signs. Thus no choice of phases makes a same-\(m\) pair orthogonal.

If \(m\ne m'\), then \(\Re(g)=0\). Equal \(\ell,\ell'\) give
\(q=-\bar r\), hence \(x=y=0\) for all phases. For distinct
\(\ell,\ell'\) both coefficients of \(x,y\) are nonzero, so vanishing
would again require \(q=-\bar r\). But \(q/\bar r\) is then
\(-\omega\) or \(-\omega^2\). Orthogonality therefore occurs precisely
for different \(m\)'s and equal \(\ell\)'s, giving eight
two-parameter families of orthogonal pairs.

\begin{corollary}\label{cor:circle-max}
Let \(\mathcal C\) be the union of the eight displayed circles.
The largest number of mutually orthogonal rays in \(\mathcal C\) is two.
It is still two in \(\mathcal I\cup\mathcal C\).
\end{corollary}
\begin{proof}
Among three rays of \(\mathcal C\), two have the same \(m\) and hence
nonzero overlap. For an attaining pair take \(m=0,1\) with
\(\ell=0\), \(s=1\) and phase \(1\) on both circles.
For the enlarged set, Theorem~\ref{thm:quat-isolated-pairs} excludes
a triple in \(\mathcal I\). It remains to separate the two sets.
For each of the 384 boxes and eight circles, \texttt{certify\_mixed.py}
checks an overlap modulus greater than \(3/40\) on a rational mesh of
192 phases. Each phase is within \(1/48\) radians of the mesh. The
normalized circle vector moves by at most the angular displacement,
and the combined error from the box and the rounded circle entries is
less than \(3\cdot10^{-9}\). Thus every such overlap has modulus
greater than \(3/40-1/48-3\cdot10^{-9}>1/20\).
No orthogonal pair can have one ray in each set.
\end{proof}

\begin{proposition}\label{prop:quat-circle-pairs}
On each of these eight families, the phase pairs permitting a third
orthogonal unbiased ray lie in a real algebraic set of dimension at
most one. In particular they have area zero in the two phase angles.
\end{proposition}
\begin{proof}
At the phase pair \((1,1)\), the linear constraints leave eight
coordinates and the restricted quadratics span all 36 quadratic
monomials. For each family the certificate exhibits nonzero pivot
minors by reduction modulo 241, sending
\(\exp(2\pi i/24)\) to \(2\). Conjugate phases are replaced by their
inverses on the unit circles. The same pivots are rational functions
of the two phases. Their numerators and denominators are therefore
simultaneously nonzero outside the zero set of a Laurent polynomial
which is nonzero at \((1,1)\). Wherever those pivots persist, the
quadratics again force the bivector to vanish. A nonzero Laurent
polynomial on the real two-torus has a zero set of dimension at most one.
\end{proof}

One explicit question concerns pairs of the form \((x,ix)\), where
\(i\) multiplies each coordinate on the left. On the circles labeled
\((0,\ell,s)\) and \((1,\ell,s)\), take the respective phases \(u\)
and \(v=iu\). The change from \(m=0\) to \(m=1\) negates \(w\),
so the second row-phase vector \(h'\) equals \(ih\). The displayed
formula for the rays then gives the second ray as \(ix\).
For these four curves the separate trace check takes
\[
       u=\exp(2\pi i h/24),\quad v=iu,\qquad 0\le h<24.
\]
This gives 24 points on each curve, 96 in all. At every point the checker selects sixteen independent
linear constraints and applies Lemma~\ref{lem:quat-physical-trace} in
the twelve remaining coordinates. The v1.5 supplement's
\texttt{circle-trace-24-receipt.json} records the circle labels,
phase exponent, selected rows, trace and quadratic errors, and cubic
upper bound for each point. Running \texttt{verify\_circle\_trace.py}
with \texttt{--all24} reconstructs the witnesses.

Can \((x,ix)\) at any other phase on these curves admit a third
orthogonal unbiased ray? The finite trace check leaves that question
open. Proposition~\ref{prop:quat-circle-pairs} bounds the dimension of the
possible exceptional set on each phase torus. Its exact locus is also
open. More generally, every triple would need a ray outside
\(\mathcal I\cup\mathcal C\). If the triple contained a member of
\(\mathcal I\), both other rays would have to lie outside this union.
A fifth unbiased basis would require six mutually orthogonal rays
unbiased to the quartet.

%% file: interpretation.tex
\section{What the four results tell us}\label{sec:synthesis}

For complex pure states, some bias survives every choice of three
mutually unbiased measurements in dimension six. An observer can see
it simply by counting matches between two copies. The weakest triple
has a floor of about $17.07911\%$, above the one-in-six reference.
The isolated triple has the largest floor, about $17.95876\%$. The
continuous family stops about $0.20290$ percentage points below it.
For instance, $17.85\%$ can be the agreement of a state, but cannot
be the \emph{floor} for a triple. At the family center the floor is
about $17.46118\%$, and exactly 36 preparations tie. The corresponding
counts are 12 at the weakest boundary triple, 24 at the strongest
boundary triple and 72 at the isolated triple.

The isolated value shows how the pieces fit together at a smaller
scale. One explicit state reaches the proposed floor. A positive
matrix proves that every state stays above or at it. Symmetries
give a list of states that tie, and the equality equations show that
the list is complete. That settles one triple. At the next scale, the
two endpoint proofs settle the continuous family. Connecting its
parameters fills in every intermediate height. The classification
then tells us that adding the isolated value exhausts the complex
possibilities.

The same experiment distinguishes two ideal preparations. Suppose the
two copies are either in the same unknown pure state or both in the
maximally mixed state \(I_6/6\). In the latter case the match probability
is exactly \(1/6\) in every setting. In the former the guaranteed excess
is \(m(T)-1/6\), about \(1.2921\) percentage points for the isolated
triple and \(0.4124\) for the weakest triple. The isolated triple gives
about \(3.13\) times the guaranteed contrast. This test detects a
departure from uniform outcomes. By itself it cannot identify which
pure state was prepared.

How often would chance hide the excess in the opening experiment?
Choose the triple and pure state that attain \(E_-\) and draw a fresh
setting uniformly for each pair. With independent trials in each
batch and \(n=10{,}000\), the box and dice match counts are independent
binomial variables \(X\sim\operatorname{Bin}(n,E_-)\) and
\(Y\sim\operatorname{Bin}(n,1/6)\). Conditioning on the dice count gives
\[
 \Pr(X\le Y) = \sum_{k=0}^{n}\Pr(Y=k)\Pr(X\le k)\simeq 0.221 .
\]

Theorem~\ref{thm:map} makes a different prediction
(Figure~\ref{fig:trip}). If you
slide the pin outward, the lowest match rate varies continuously.
Nevertheless, on every interior spoke the best way to prepare the
state changes abruptly once. Near a crossing, both choices give
nearly the same rate. Exactly at the crossing, both are optimal.
The map locates this change even when its effect on the rate
would be hard to see in a finite experiment.

Returning to the isolated triple, its three settings extend to four
over the quaternions. Each known unbiased message makes every number equally likely.
Two mutually orthogonal messages can therefore be distinguished by a
suitable measurement, even though these four settings give identical
outcome distributions for the two. The obstruction is now about how
many such messages can coexist. None of the pairs formed from the
384 certified isolated rays can be part of a triple, even with a
third ray from outside the list. Across the 384 rays and the eight circles together, the largest
orthogonal set still has exactly two members (Corollary~\ref{cor:circle-max}).
One concrete question survives. On the equal-sign circles, can a pair
\((x,ix)\) admit a third unbiased ray outside this union? Section~\ref{sec:quat-extensions}
excludes 24 phases on each of four such curves. Other exceptional phase
pairs and rays outside the catalog also remain possible. An unrestricted
triple would let the quartet hide three distinguishable preparations.
Forming a fifth unbiased basis would require six of them.

%% file: checker-guide.tex
\clearpage
\begingroup
\captionsetup{hypcap=false}
\footnotesize
\newcommand{\checkrow}[2]{\parbox[t]{.285\linewidth}{\raggedright #1\strut\par}&%
\parbox[t]{.665\linewidth}{\raggedright #2\strut\par}\\[.4em]}
\noindent\captionof{table}{Checks for earlier results. Bold names are earlier jobs in the v1.5.1 reader, run with \texttt{verify.py}. See Sections~\ref{sec:mapproof} and~\ref{sec:crease} and the Methods section for the new map.}\label{tab:evidence}
\noindent\begin{tabular}{@{}l@{\hspace{.9em}}l@{}}
\toprule
\checkrow{\textbf{Claim and replay job}}{\textbf{Inputs, mathematical test and recorded result}}
\midrule
\checkrow{Lower endpoint and 12 rays (Theorem~\ref{family:spectrum})\par
\textbf{\texttt{boundary}, \texttt{minimum}}}{The rational box in
\nolinkurl{strict-local-minimum.json} specifies the stationary state.
The first job checks all states and the 12 minimizers at
\(\alpha=1\). The second runs \nolinkurl{verify_family.py}. Its 190 disk
certificates, 2,518 strict cells and a local comparison exclude
every lower floor.}
\checkrow{Center floor and all 36 rays (Theorem~\ref{thm:center})\par
\textbf{\texttt{center}}}{\nolinkurl{check_t1_local.py} verifies the witness
and orbit. \nolinkurl{verify_bridge.py} bounds the residual and
\nolinkurl{verify_condition.py} bounds the 916th singular value.
\nolinkurl{check_cubic_locus.py} proves the orbit exhausts equality.}
\checkrow{Upper endpoint and 24 rays (Theorem~\ref{family:spectrum})\par
\textbf{\texttt{maximum}}}{In \nolinkurl{family-maximum.zip}, \nolinkurl{verify_newton_tip.py}
tests the 24 neighborhoods. The height enclosure is in
\nolinkurl{tip-height-receipt.json}. The 787-square cover bounds the
exterior. Locally \nolinkurl{moving_caps.py} checks the four trial scores
using \nolinkurl{slopes.json} (Sec.~\ref{family:maximum}).}
\checkrow{Isolated floor, agreement bounds and margin (Theorem~\ref{j:wall},
Corollary~\ref{j:agreement}, Appendix~\ref{app:certificate})\par
\textbf{\texttt{published}}}{The v1.3 \(Q\) and its witness give 10,860 occupied coefficient positions,
71 kernel columns and 370 positive, strictly dominant rows.
\nolinkurl{check_margin_exact.py} locates the least row ratio at row 23.
The explicit state attains the floor. A basis vector attains the cited
Wu--Yu--M{\o}lmer upper bound.}
\checkrow{All 72 isolated equality rays (Theorem~\ref{thm:isolated-orbit})\par
\textbf{\texttt{isolated}}}{\nolinkurl{isolated-equality.zip} uses \(Q\) and the attaining state's
projector. \nolinkurl{replay.py} and \nolinkurl{audit.py} check the orbit and
the two rank bounds (1,104 and 1,470). See \nolinkurl{receipt.json} and
\nolinkurl{audit-receipt.json}.}
\checkrow{Exhaustion of complex floors (Corollary~\ref{family:all})}{The endpoints and continuity give the interval. The Gram bound and orbit check give
the isolated case. Exhaustion uses the external classification
\cite[Theorem~3(3)]{CardenesTindall2026} or
\cite[Theorem~9.8, Appendix~A.1]{JaswalFamily}.}
\addlinespace[.1em]
\checkrow{Uniform qutrit readings (Proposition~\ref{prop:qutrit-agreement})}{The analytic proof sums the second moments of the three equally spaced
needles over perpendicular axes to obtain \(\bar C=2/9\).}
\checkrow{Quaternionic quartet, fixed pair and nonextension
(Propositions~\ref{prop:h6}, \ref{prop:pair}, \ref{prop:no-third})\par
\textbf{\texttt{published}, \texttt{fixed-pair}}}{\nolinkurl{check_quaternionic.py} checks the four bases. In
\nolinkurl{fixed-pair-v1.4.zip}, \nolinkurl{replay.py} runs both
implementations for the displayed pair and both for the nonextension
test of Appendix~\ref{app:no-third}.}
\checkrow{Two isolated rays in a triple (Theorem~\ref{thm:quat-isolated-pairs},
Lemma~\ref{lem:quat-physical-trace})\par
\textbf{\texttt{regular}, \texttt{pairs}}}{Of 73,536 screened pairs, 816 require extension checks.
Quadratic witnesses exclude 624. For the other 192,
\nolinkurl{trace-cubic-receipt.json} records the largest certified upper
bound as \nolinkurl{max_cube_upper_scaled} divided by \nolinkurl{scale}.
Each bound must be strictly below \(1/8\).
\nolinkurl{audit_pair_coverage.py} checks the case sets against the
graph and requires an empty uncovered set.}
\checkrow{Maximum on the 384 rays and eight circles (Corollary~\ref{cor:circle-max})\par
\textbf{\texttt{regular}}}{\nolinkurl{certify_circles.py} checks every relative phase on the circles. Same-label rays have
nonzero overlap. \nolinkurl{certify_mixed.py} separates every isolated ray
from every circle. The pair theorem covers two isolated rays. A circle pair attains two.}
\checkrow{Third ray anywhere for a circle pair
(Proposition~\ref{prop:quat-circle-pairs})\par
\textbf{\texttt{circles}}}{\nolinkurl{verify_circle_pluecker.py} tests nonzero pivot minors for
eight families. \nolinkurl{verify_circle_trace.py} tests the 96
specified phase pairs. See \nolinkurl{circle-pair-receipt.json} and
\nolinkurl{circle-trace-24-receipt.json}.}
\bottomrule
\end{tabular}
\par\endgroup
\clearpage

%% file: appendix-witness.tex
\section{Checking the attaining state}\label{app:witness}

Use the computational order \((0,0),(0,1),(0,2),(1,0),(1,1),(1,2)\),
with qubit index first. In Section~\ref{j:witness} the three
unnormalized columns \(w_0,w_1,w_2\) have entries in
\(\ZZ[\zeta]\), where \(\zeta=e^{i\pi/12}\) satisfies
\(\zeta^8-\zeta^4+1=0\). Write \(v_*=\sum_k\lambda_k w_k\).
In the order of those columns the coefficient magnitudes squared are
\(n_b/N_0,n_c/N_1,n_a/N_2\) and the phases are
\(-\pi/3,\pi/3,0\). The factor \(N_k\) is the squared norm of \(w_k\).

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lccc@{\hspace{1.4em}}ccc@{}}
\toprule
 & \multicolumn{3}{c}{First qubit outcome} &
   \multicolumn{3}{c}{Second qubit outcome}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}
Setting & \(0\) & \(1\) & \(2\) & \(0\) & \(1\) & \(2\)\\
\midrule
\(Z_2\otimes Z_3\) & \(c\)&\(b\)&\(b\)&\(c\)&\(a\)&\(a\)\\
\(X_2\otimes Q_0\) & \(c\)&\(b\)&\(b\)&\(c\)&\(a\)&\(a\)\\
\(Y_2\otimes Q_1\) & \(c\)&\(a\)&\(a\)&\(c\)&\(b\)&\(b\)\\
\bottomrule
\end{tabular}
\caption{The eighteen exact probabilities of the exhibited state,
in qubit eigenvalue order \(+1,-1\) for \(Z_2,X_2,Y_2\).
Qutrit outcomes are columns \(0,1,2\) in each of the bases \(Z_3,Q_0,Q_1\). Here
\(a=(21+\sqrt6+6\sqrt2-3\sqrt3)/120\),
\(b=(21+\sqrt6-6\sqrt2+3\sqrt3)/120\), and \(c=(9-\sqrt6)/60\).}
\label{app:profile}
\end{table}

The check can be made in the degree-sixteen field
\(K=\QQ(\zeta)(\sqrt5)\). For any basis column \(b\), put
\(s_k=\langle b,w_k\rangle\) and
\(\Lambda_{kl}=\bar\lambda_k\lambda_l\). Then
\[
  |\langle b,v_*\rangle|^2
       =\sum_{k,l}\Lambda_{kl}\bar s_k s_l .
\]
Only pairwise products of the coefficients enter. The positive square
roots needed for the off-diagonal entries are
\[
\begin{aligned}
 \sqrt{n_an_b}&=(1+\sqrt6)/20,\\
 \sqrt{n_an_c}&=(-\sqrt2+3\sqrt3+3\sqrt{10}+\sqrt{15})/40,\\
 \sqrt{n_bn_c}&=( \sqrt2-3\sqrt3+3\sqrt{10}+\sqrt{15})/40 .
\end{aligned}
\]
The three expressions are positive, and the attainment program checks
their squares and product in \(K\). To assemble the coefficient Gram matrix
of \(v_*\), it uses the phases above and
\(\sqrt{N_0N_1}=\sqrt{N_1N_2}=3\sqrt6,\ \sqrt{N_0N_2}=N_0\).
It also checks Hermitian symmetry, positive diagonal entries, vanishing
\(2\times2\) principal minors, and
\(\Lambda_{01}\Lambda_{12}=\Lambda_{02}\Lambda_{11}\) with
\(\Lambda_{01},\Lambda_{02}\ne0\). Orthogonality of the \(w_k\) and
\(n_a+n_b+n_c=1\) then give \(\|v_*\|=1\).

Each entry of Table~\ref{app:profile} is an exact equality in \(K\).
Summing the two qubit outcomes for a fixed qutrit outcome gives the
three probabilities \(2c,a+b,a+b\). Summing over qutrit outcomes
instead gives \(c+2b,c+2a\) for the first two settings,
in reverse order for the third. The three Bloch components of the reduced qubit have
absolute value \((2\sqrt2-\sqrt3)/10\), so its Bloch vector has
length \((2\sqrt6-3)/10\). Its eigenvalues, the Schmidt weights of
this particular state, are therefore
\((7+2\sqrt6)/20\) and \((13-2\sqrt6)/20\).
In each setting the agreement probability for two independent copies
is \(2(a^2+b^2+c^2)=(24-\sqrt6)/120\). For a general pure state it
is the uniform average over the settings that has this lower bound.

%% file: appendix-certificate.tex
\section{The global certificate}\label{app:certificate}

Let \(w_j\) run over the eighteen basis vectors, and let
\[
 G(v)=\sum_{j=1}^{18}
 \bigl(|\langle w_j,v\rangle|^2-\|v\|^2/6\bigr)^2
       -\tfrac{4-\sqrt6}{40}\|v\|^4 .
\]
The deposited certificate consists of a \(441\times441\) symmetric
matrix \(Q\) over \(\QQ(\sqrt2,\sqrt3)\) and a choice of real
coordinates \(\tilde z\) for the Hermitian matrix \(\sigma(v)\sigma(v)^*\),
where \(\sigma(v)\) is the coordinate vector of \(v\otimes v\) in
\(\operatorname{Sym}^2(\CC^6)\).
Order the pairs \(0\le i\le j<6\) lexicographically and set
\(\sigma_{ii}=v_i^2\) and \(\sigma_{ij}=\sqrt2\,v_i v_j\) for \(i<j\).
With \(H=\sigma\sigma^*\), the vector \(\tilde z\) lists the 21 diagonal
entries first, then \(\sqrt2\,\operatorname{Re}H_{ab}\), then
\(\sqrt2\,\operatorname{Im}H_{ab}\). Both 210-entry blocks use
lexicographic order on \(0\le a<b<21\).
The upper bound requires both a polynomial identity and positive
semidefiniteness.

\paragraph{Files and replay.}
To check the attaining state and the global bound, extract the open
v1.5.1 reader \cite{ErlweinReader} and run from its root
\begin{quote}\small\ttfamily
python -B verify.py published
\end{quote}
The original certificate and positivity witness use these filenames:

\begin{quote}\small\raggedright
\nolinkurl{global-wall-certificate-Q-exact.json.gz} stores \(Q\).\par
\nolinkurl{global-wall-certificate-psd-witness.json} stores the kernel
columns \(U\) in \texttt{kernel} and the complement \(C\) in \texttt{W}.
\end{quote}

\paragraph{The polynomial identity.}
The independent checker rebuilds the isolated triple, expands
\(\tilde z^{\mathsf T}Q\tilde z\) and \(G(v)\|v\|^4\) independently,
and compares coefficients. There are \(126=\binom94\) monomials
of degree four in six variables. In the resulting \(126\times126\)
coefficient array, \(10{,}860\) positions occur in the union of the
two sparse expansions. Exact comparison agrees at all of them. The
remaining \(5{,}016\) positions vanish on both sides. Equality of
these polynomials gives equality for every \(v\).

\paragraph{Positivity.}
Let \(U\) contain the \(71\) proposed kernel columns over
\(\QQ(\sqrt2,\sqrt3,\sqrt5)\) and \(C\) the \(370\) integer complement
columns. The global checker verifies \(QU=0\). For the prime
\(p=67{,}108{,}439\), it maps \(\sqrt2,\sqrt3,\sqrt5\) to square
roots of \(2,3,5\) in \(\mathbb F_p\) and inverts the column
denominators modulo \(p\). The resulting matrix \([C\mid U]\) has
full rank modulo \(p\), so its determinant is nonzero over the reals.
For \(S=C^{\mathsf T}QC\), all \(370\) diagonal entries are positive.
Define
\[
 m_i=\frac{S_{ii}-\sum_{j\ne i}|S_{ij}|}{S_{ii}} .
\]
Every \(m_i\) exceeds \(0.99999\). The exact comparison locates the
smallest ratio at row 23 in the verifier's indexing and gives
\(0.9999985<m_{23}<0.9999987\). Thus \(S\) is positive definite
by strict diagonal dominance. Since \(QU=0\) and \(Q\) is symmetric,
\[
 [C\mid U]^{\mathsf T}Q[C\mid U]=
 \begin{pmatrix}S&0\\0&0\end{pmatrix}.
\]
Congruence gives \(Q\succeq0\) and \(\ker Q=\operatorname{span} U\).
For a unit vector \(v\), \eqref{j:certificate-id} now gives
\(\tfrac56(W-f(v))=\tilde z(v)^{\mathsf T}Q\tilde z(v)\ge0\).
For the quantitative margin, the checker orders the exact ratios
by multiplying across their positive diagonal denominators and tests
both rational endpoints the same way. The positivity proof above needs
only \(S_{ii}>0\) and \(S_{ii}-\sum_{j\ne i}|S_{ij}|>0\) on each row.
The separate exact comparison is recorded in the v1.3 file
\nolinkurl{receipts/margin-exact.txt}.

\paragraph{A second check of the identity.}
Independently of the coefficient comparison, the construction checks
\(D(v)=\tilde z^{\mathsf T}Q\tilde z-G(v)\|v\|^4\) by symmetry. The
calculation uses a group of \(432\) projective unitary and
antiunitary symmetries of the triple.
For three generators, transport in the \(441\) coordinates is
certified on a rational determining set of rank \(441\).
For each generator the Gram form is unchanged modulo \(270\) primes
in all four embeddings of \(\QQ(\sqrt2,\sqrt3)\). Their product exceeds
the bound on the cleared integer differences, proving exact equality.
The generators also permute the eighteen projectors and preserve the
norm, so both terms of \(D\) are invariant. The space
of invariant real forms of bidegree \((4,4)\) has dimension \(56\).
An evaluation matrix at \(82\) rational points has rank \(56\)
modulo a prime, and \(D\) vanishes exactly at each point. The
evaluation map is injective on that space, which gives \(D=0\)
everywhere.

\paragraph{What equality determines.}
The matrix has a 71-dimensional kernel. A unit vector attains the
bound exactly when its lifted coordinates lie in that kernel.
Theorem~\ref{thm:isolated-orbit} imposes the additional polynomial
relations satisfied by a lift of a pure state and identifies
all 72 minimizing rays.

%% file: appendix-pair.tex
\section{Certifying the quaternionic orthogonal pair}\label{app:pair}

Use the four bases of Proposition~\ref{prop:h6}. In \(B_{t+1}\),
where \(t=0,1,2\), the column indexed by \((c,\epsilon)\) has entry
\[
 \omega^{tr^2+rc}(1,\epsilon a_t)_k/\sqrt6
\]
at coordinate \((r,k)\), with \(r,c\in\ZZ/3\), \(k=0,1\),
\(\epsilon=\pm1\), and \((a_0,a_1,a_2)=(1,i,j)\).
The displayed order of the complex and quaternionic factors fixes
the multiplication convention.

\paragraph{The polynomial system.}
An unbiased vector has all six coordinate norms \(1/\sqrt6\).
Fix its right scalar so that the first coordinate is positive.
Writing \(v=(1,y)/\sqrt6\) leaves twenty real variables. Five
norm equations and five column equations from each of the other
three bases give a square system \(F(y)=0\) over \(\QQ(\sqrt3)\).
The sixth column equation in a basis follows by Parseval.
More explicitly, scaling a nonstandard column by \(2\sqrt6\) gives
a column \(b\) for which the constraint is
\(\lvert\langle b,(1,y)\rangle\rvert^2=24\). Both checkers order
each quaternion by its components along \(1,i,j,ij\).
The paths below use the \nolinkurl{proofs/} directory of the v1.3 kit.
The v1.5.1 reader bundles the v1.4 fixed-pair supplement. From the
reader root, run \texttt{python -B verify.py fixed-pair}.

\paragraph{The contraction.}
The table gives the components of \(10^{14}y_0\) at each coordinate.
\begin{center}
\small
\(\begin{array}{@{}crrrr@{}}
\toprule
(r,k) & 1 & i & j & ij \\
\midrule
(0,1) & 0 & 0 & 73205080756888 & -68125003863321 \\
(1,0) & 68955126507147 & -15658560865651 & -51047542151126 & 48930036177475 \\
(1,1) & -26849832194731 & 65414727020104 & -39811260850906 & 58438544724018 \\
(2,0) & -20916851757215 & 67546171709185 & 16850883262223 & 68673486392369 \\
(2,1) & 43225899283669 & 55960000278039 & -30703633865740 & -63696835615583 \\
\bottomrule
\end{array}\)
\end{center}
The first checker, \nolinkurl{proofs/verify_mub6_unbiased_pair.py},
encloses the Jacobian \(DF(y_0)\) entrywise and rounds each interval
midpoint to six decimal places to form a rational matrix \(A\).
It inverts \(A\) exactly and puts \(T(y)=y-A^{-1}F(y)\).
On the closed box of sup-norm radius
\(r=10^{-9}\) about \(y_0\), the rational bounds give
\[
 \|A^{-1}\|_\infty<5,\qquad
 \sup_y\|DT(y)\|_\infty<10^{-4},\qquad
 \|T(y_0)-y_0\|_\infty<10^{-11}.
\]
Since \(10^{-11}+10^{-4}r<r\), the map contracts the box into
itself. The contraction mapping theorem gives a fixed point.
Invertibility of \(A\) implies \(F(y)=0\) there.

A second checker, \nolinkurl{proofs/check_pair.py}, takes only the
center coordinates from the first program. It reconstructs the
quartet, verifies its \(144\) within-basis and \(216\) cross-basis
identities, and evaluates \(DF(y_0)\) exactly in \(\QQ(\sqrt3)\).
Substituting \(4330127/2500000\) for \(\sqrt3\) in this Jacobian
gives a different rational matrix \(\widehat A\). The checker verifies its
inverse by multiplication. Since \(F\) is quadratic, its constant
Hessians bound the variation of \(DF\) throughout the box. For
\(\widehat T(y)=y-\widehat A^{-1}F(y)\) it bounds the Lipschitz constant by
\(7.140\times10^{-6}\) and the center displacement by
\(4.879\times10^{-15}\), rounded upward. Thus this map also sends the
box strictly into itself. Either calculation proves that \(F\) has
a root in this box.

\paragraph{The orthogonal partner.}
At the certified root, \(v\) is a unit vector unbiased to all four
bases. Changing the signs of its three \(k=1\) coordinates interchanges
the two signs \(\epsilon\) in each nonstandard setting. The partner
therefore has the same unbiasedness property. Their inner product
is \(3/6-3/6=0\), since each quaternionic coordinate has squared norm
\(1/6\). This proves Proposition~\ref{prop:pair}.

%% file: appendix-no-third.tex
\section{Why the certified pair cannot be extended}\label{app:no-third}

Write \(v=x/\sqrt6\) for the vector of Appendix~\ref{app:pair}.
The twenty variable real components of \(x\) lie in the box of radius
\(10^{-9}\) about the center given there, and \(x_{00}=1\). Suppose
\(z/\sqrt6\) is any unit vector unbiased to all four bases and
orthogonal to \(v,Dv\). Only \(x\) is enclosed in the certified box.
The argument ranges over every possible \(z\in\mathbb H^6\).

\paragraph{Relative phases.}
Unbiasedness to the coordinate basis gives
\(\lvert x_{rk}\rvert=\lvert z_{rk}\rvert=1\). Adding and subtracting the
two orthogonality equations gives \(\sum_r\bar x_{rk}z_{rk}=0\) for
each \(k=0,1\). Put \(d_k=\bar x_{0k}z_{0k}\). The three units
\(\bar x_{rk}z_{rk}\bar d_k\) sum to zero, and the first is 1. If the
second is \(b\), the third is \(-1-b\). Thus \(|1+b|=1\), forcing
\(\operatorname{Re} b=-1/2\). Define the polynomial phase factors
\[
  L_0(n)=1,\qquad L_1(n)=-\tfrac12+\tfrac{\sqrt3}{2}n,\qquad
  L_2(n)=-\tfrac12-\tfrac{\sqrt3}{2}n .
\]
For unit imaginary \(n\), \(L_r(n)=\exp(2\pi r n/3)\).
It follows that \(z_{rk}=x_{rk}L_r(n_k)d_k\) for two unit imaginary
quaternions \(n_0,n_1\). A common right phase lets us set \(d_0=1\)
and \(d_1=q\), with \(|q|=1\).

\paragraph{Adding the signs.}
Write \(P(h)=h_0+i h_1\) for projection onto the complex slice.
For \(y=x,z\), add the squared overlaps with the \(+\) and \(-\)
columns for fixed \(t,c\) in Appendix~\ref{app:pair}. The cross term
cancels, and the extra left factor \(\bar a_t\) on the \(k=1\) term
has norm one. With unnormalized columns and coordinates this gives
\[
 \sum_{k=0}^1\left|\sum_{r=0}^2\omega^{-(tr^2+cr)}y_{rk}\right|^2=6 .
\]
The diagonal terms sum to 6. For \(s\in\ZZ/3\), put
\(u_s=P(\sum_k y_{s+1,k}\bar y_{sk})\). Pairing off-diagonal terms
with their conjugates leaves
\(\operatorname{Re}(\omega^{-c}\sum_s\omega^{-t(2s+1)}u_s)=0\).
For each \(t\), the three choices of \(c\) force the complex sum to
vanish. Inverting the three-point Fourier transform in \(t\) gives
\(u_0=u_1=u_2=0\).

For cyclic neighbors \(r=s+1\bmod 3\), the phase product
\(L_r(n_k)\overline{L_s(n_k)}\) of a genuine candidate equals
\(-1/2+(\sqrt3/2)n_k\). Insert the relative phases of \(z\) above.
The constant term vanishes by the identity for \(x\), leaving
\[
 P\!\left(x_{r0}n_0\bar x_{s0}+x_{r1}n_1\bar x_{s1}\right)=0 .
\]
This is a real \(6\times6\) homogeneous system. Order the pairs as
\((1,0),(2,1),(0,2)\), taking the real component then the
\(i\)-component for each. The columns are the \(i,j,ij\) components
of \(n_0\), followed by those of \(n_1\). Discard the first row.
Let \(h_j=(-1)^{j-1}\det M_{\widehat j}\), where \(M_{\widehat j}\)
removes column \(j\) from the retained five rows (\(1\le j\le6\)).
By cofactor expansion \(h\) lies in their nullspace. The first interval
below proves that these rows have rank five. Since \(|n_0|=1\),
the only possible axis pairs are \(\pm h/\|(h_1,h_2,h_3)\|_2\).
Dropping the first row and the second unit-norm condition preserves
every genuine candidate.

\paragraph{Subtracting the signs.}
For each of the two choices form \(Y_{rk}=x_{rk}L_r(n_k)\) with the
polynomials above, which are defined even for a relaxed axis of
nonunit norm. Set
\[
 A_{tc}=\sum_r\omega^{-(tr^2+cr)}Y_{r0},\qquad
 B_{tc}=\bar a_t\sum_r\omega^{-(tr^2+cr)}Y_{r1}.
\]
The two squared sign overlaps are proportional to
\(\lvert A_{tc}\pm B_{tc}q\rvert^2\) with the same scale.
Their equality requires
\(\operatorname{Re}(\overline{A_{tc}}B_{tc}q)=0\). These nine real
linear equations on the four components of \(q\) have coefficient rows
given by the components of \(\overline{\overline{A_{tc}}B_{tc}}\).
Index these rows by \(3t+c\) starting at zero. The following
enclosures hold throughout the box of Appendix~\ref{app:pair}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Certified interval\\
\midrule
\(h_1^2+h_2^2+h_3^2\) & \((7.60769,\,7.60770)\)\\
Positive axis choice, determinant on rows \(4,5,7,8\) &
  \((38.9175,\,38.9178)\)\\
Negative axis choice, determinant on rows \(1,6,7,8\) &
  \((-46.6371,\,-46.6368)\)\\
\bottomrule
\end{tabular}
\end{center}
Both \(4\times4\) determinants exclude zero. Thus both systems force
\(q=0\), contrary to \(|q|=1\). This proves Proposition~\ref{prop:no-third}.

The v1.4 fixed-pair supplement supplies two implementations of
this certificate. They use the same input box, reduction and minors.
One represents quaternions by four real components and rounds interval
endpoints outward on a \(10^{-24}\) grid. The other uses pairs of
complex numbers and rational interval endpoints. The receipt gives the
exact endpoints underlying the displayed bounds.